\documentclass[11pt]{amsart}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{sections/lean-unicode}
\usepackage{fancyvrb,booktabs,longtable,array,tabularx}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Report: The Chowla and twin primes conjectures over Fq[T] in characteristic 2},pdfauthor={Zach Conn}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[Chowla and twin primes in characteristic two]{Report: The Chowla and twin primes conjectures over $\mathbb F_q[T]$ in characteristic $2$}
\author{Investigator: Zach Conn}
\email{zpconn@gmail.com}
\subjclass[2020]{11T55, 11N05, 14F20, 68V20}
\date{December 7, 2026}
\begin{document}
\begin{abstract}
We prove cancellation with a power saving in $k$-point correlations of the polynomial M\"obius function at fixed pairwise distinct shifts over a field of order $q=2^a>4(2k)^{4k}/(2k-1)^{4k-2}$. For $q\ge 2^{19}$ and any nonzero shift $h$, the number of monic primes $P$ of degree $n$ for which $P+h$ is prime is $\mathfrak S_q(h)q^n/n^2+O_{q,h}(q^{(1-\varepsilon)n})$, where $\varepsilon>0$ depends only on $q$.

We follow the strategy of Sawin and Shusterman. Berlekamp's discriminant expresses the M\"obius sign on fourth-power fibres as an additive character. We estimate the resulting sums on hyperplane complements by bounding the degrees and dimensions of compactly supported cohomology, then applying the trace formula and Deligne's weight bound. A symmetric divisor decomposition gives the prime-pair estimate. The project was primarily an engineering effort. The Lean development contains the primary proof of all six results and uses Mathlib and Axiom Math's formalization of \'etale cohomology. We used GPT-6.2 Astra to generate this human-readable exposition of the proof.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:introduction}
Chowla's conjecture predicts cancellation when we multiply the signs of the M\"obius function at distinct translates of the same integer. The twin prime conjecture asks whether an integer and its translate can both be prime infinitely often, for instance when the translate is by two. Over a polynomial ring the size of the ground field and the degree of the polynomial give two different limiting problems. Here we fix the field, fix the shifts, and let the degree tend to infinity. In characteristic two the shift is a nonzero polynomial $h$.

Sawin and Shusterman obtained fixed-field estimates in odd characteristic. Their Theorem~1.1 counts prime pairs of a specified norm and their Theorem~1.3 gives Chowla cancellation summed over norms up to a bound. After the latter theorem they also give a power saving. Their Remark~1.10 asks about characteristic two \cite{SawinShusterman}. The results below are the characteristic-two analogues. Carmon had previously treated Chowla correlations in characteristic two with degree fixed and field size growing \cite{Carmon}. The fixed-field prime-pair estimates of Gou, Wang and Xu concern odd fields \cite{GouWangXu}.

\subsection*{Arithmetic notation}
Write $\mathcal M_n$ for the monic degree-$n$ polynomials in $\mathbb F_q[T]$, with $\mathcal M_0=\{1\}$ and $\deg 0=-\infty$. For $f\ne0$ put $|f|=q^{\deg f}$, the size of its residue ring, and put $|0|=0$. Primes are monic irreducibles. On monic polynomials, $\mu(f)$ is zero when $f$ has a repeated prime factor and is $(-1)^s$ when $f$ is a product of $s$ distinct primes. We put $\Lambda(P^j)=\deg P$ for a prime $P$ and $j\ge1$, and put $\Lambda=0$ elsewhere. All sums over $\mathcal M_n$ include each polynomial once.

\begin{theorem}[Chowla]\label{thm:chowla}
Let $a$ be a nonnegative integer, $q=2^a$, and $k\ge1$ an integer. Suppose
\[
 q>\frac{4(2k)^{4k}}{(2k-1)^{4k-2}}.
\]
There exists $\delta>0$ such that for every ordered family of $k$ pairwise distinct shifts $h_i\in\mathbb F_q[T]$ there is a $C>0$ satisfying, for every integer $n\ge0$ with $\deg h_i<n$ for every $i$,
\[
 \left|\sum_{f\in\mathcal M_n}\prod_{i=1}^k\mu(f+h_i)\right|
 \le C q^{(1-\delta)n}.
\]
\end{theorem}

For a nonzero shift define $\nu_h(P)=1$ if $P\mid h$ and $\nu_h(P)=2$ otherwise. These are the numbers of residues modulo $P$ excluded by the pair of primality conditions. Normalizing the fraction of allowed residues by the density for two independent tests gives the product
\[
 \mathfrak S_q(h)=\prod_P \frac{1-\nu_h(P)/|P|}{(1-1/|P|)^2}.
\]
We give its convergence statement separately because it has wider scope than the correlation estimates.

\begin{theorem}[Convergence]\label{thm:product}
For every finite field $F$ of order $q$ and every $0\ne h\in F[T]$, the net of products of the displayed factors over finite sets of primes of $F[T]$, ordered by inclusion, converges in $\mathbb R$.
\end{theorem}

\begin{theorem}[Positivity]\label{thm:positive}
Let $q=2^a\ge2^{19}$. For every $0\ne h\in\mathbb F_q[T]$ one has $\mathfrak S_q(h)>0$.
\end{theorem}

\begin{theorem}[Weighted prime pairs]\label{thm:weighted}
Let $q=2^a\ge2^{19}$. There exists $\delta>0$ such that for every $0\ne h\in\mathbb F_q[T]$ there exists $C>0$ such that for every nonnegative integer $n>\deg h$,
\[
 \left|\sum_{f\in\mathcal M_n}\Lambda(f)\Lambda(f+h)-\mathfrak S_q(h)q^n\right|
 \le Cq^{(1-\delta)n}.
\]
\end{theorem}

\begin{theorem}[Prime-pair count]\label{thm:count}
Let $q=2^a\ge2^{19}$. There exists $\varepsilon>0$ such that for every $0\ne h\in\mathbb F_q[T]$, as $X\to\infty$ through the powers of $q$,
\[
 \#\{P: |P|=X,\ P\text{ and }P+h\text{ prime}\}
 -\mathfrak S_q(h)\frac{X}{(\log_q X)^2}=O_{q,h}(X^{1-\varepsilon}).
\]
\end{theorem}

\begin{theorem}[Existence in each large degree]\label{thm:infinite}
Let $q=2^a\ge2^{19}$ and $0\ne h\in\mathbb F_q[T]$. The set of primes $P$ for which $P+h$ is prime is infinite, and there is an integer $N\ge0$ such that every integer $n\ge N$ occurs as the degree of such a $P$.
\end{theorem}

The field bounds are sufficient conditions from the estimates. The saving exponent in each correlation bound is chosen before the shifts. The multiplicative constant and the degree at which the asymptotic becomes accurate may depend on their coefficients and degrees. In particular the count treats the two orientations $P$ and $P+h$ as separate choices when both occur.

\subsection*{Method and organization}
Sawin and Shusterman supply the strategy of taking fibres and estimating character sums on them. The change of characteristic calls for a different sign formula, a bound for sums with wild ramification, and new estimates for the exceptional fibres in the divisor sums. We describe the strategy and its numerical constraints next. We then state the cohomological inputs, compute the sign on a fibre, prove the geometric estimate, and assemble the Chowla bound. Section~\ref{sec:twins} computes the local main term and estimates the complementary divisor sums. Section~\ref{sec:scope} removes prime powers and deduces existence in every large degree. We close with the limits of the method and an appendix specifying the formal statements and their verification.

The cohomological foundation comes from Axiom Math's Stacks project \cite{AxiomStacks}. Mathlib provides the underlying arithmetic and algebra \cite{Mathlib}. The formalization adapts \'etale-cohomology utilities from Axiom Math's odd-characteristic LeanEval solution \cite{AxiomSolutions}. We credit Thomas Browning \cite{Browning} for the reference statement and its definitions of the norm, prime set and singular series.

\section{Summary of the strategy}\label{sec:strategy}
We seek a saving as the degree increases with the field fixed. Even a square-root estimate for a sum over a fibre can be too weak for this purpose if the constant grows too fast with the degree. We describe the fibres, the source of the constant, and the two places in the prime-pair argument where its exponential growth matters.

\subsection{Reading a sign from a fibre}
For a squarefree polynomial the degrees of its prime factors are the cycle lengths of Frobenius on its roots. Thus its M\"obius value, times $(-1)^{\deg f}$, is the sign of that permutation. In odd characteristic a square root of the discriminant changes by this sign under Frobenius. In characteristic two the alternating and symmetric Vandermonde products coincide. Berlekamp's replacement \cite{Berlekamp} is to find an element that changes by \emph{addition} of one under an odd permutation. If $b$ is that element, $b^2+b$ is symmetric and its absolute trace to $\mathbb F_2$ detects the sign. The invariant can be evaluated by taking residues at the roots of the derivative and at infinity. This shifts the calculation from the moving roots of $f$ to points that can be held fixed while $f$ varies.

Fix the coefficients of a monic degree-$n$ polynomial except those in degrees divisible by four and below $n$. Then $f=r+w(T^4)$, and the first three Hasse derivatives of $f$ are independent of $w$. Replacing each coefficient of $w$ by its square parametrizes the same fibre. At a simple root of the polynomial of odd coefficients of $r$, the variable part of the residue, after applying the trace, has a simple denominator. On writing the variable as a polynomial $v$ of degree $<D$, each such denominator takes the form $v(b)+c$. The coefficients of $v$ are coordinates on $\mathbb A^D$, and the excluded zero set of a denominator is an affine hyperplane with normal $(1,b,\ldots,b^{D-1})$. Distinct evaluation points give independent rows in sets of size at most $D$. Repeated factors require a fixed congruence on $w$ before this description holds.

\subsection{The geometric estimate and the degree saving}
Delete every zero denominator, including those whose residue vanishes. On the resulting open set $U$ the sign is a constant times the trace character applied to the sum of the simple fractions. A direction $b$ is active if, after equal translates at that evaluation point have been combined, some residue remains nonzero. The reciprocal-linear phase defines a rank-one Artin--Schreier sheaf. At a pole it has a nontrivial wild inertia character. One use of this fact controls \emph{where} cohomology occurs. Another use, through the curve conductor formula, controls \emph{how much} cohomology can occur. The two uses give different restrictions on the arrangement.

For an arrangement with $K$ indexed denominators put
\[
 B(D,K)=\sum_{j=0}^D2^j\binom Kj .
\]
Deleting one denominator and restricting to hyperplane slices bounds total cohomology by the sum of a dimension-$D$ bound for $K-1$ terms and two dimension-$(D-1)$ bounds for $K-1$ terms. This gives $B(D,K)$ by Pascal's identity. On the Vandermonde arrangements, $D-1$ active directions suffice for vanishing outside degrees $D$ and $D+1$. Frobenius eigenvalues in degree $i$ have absolute value at most $q^{i/2}$. We may therefore use $B(D,K)q^{(D+1)/2}$ for the unnormalized sum.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.17\linewidth}XX@{}}
\toprule
& Odd characteristic \cite{SawinShusterman} & Characteristic two here\\
\midrule
Sign & Pellet's formula and the quadratic character & Berlekamp's root invariant and the absolute trace\\
Variation & $r+s^p$ fixes the ordinary derivative & $r+w(T^4)$ fixes Hasse derivatives of orders one, two and three\\
Sheaf for the sign & Multiplicative Kummer character with tame ramification & Additive Artin--Schreier character with wild ramification at its active simple poles\\
Degrees & Middle degree generically. A special fibre may also contribute in the next degree. & Degrees $D,D+1$ suffice under the activity hypothesis, including special fibres.\\
Size & Generic rank $\binom{m-1}{D}$ for modulus degree $m$. Isolated singular intersections give a vanishing-cycle correction. & Total rank at most $B(D,K)$ by a Swan-conductor estimate on curves.\\
Field bound for Chowla & $q>p^2 k^2 e^2$ & $q>4(2k)^{4k}/(2k-1)^{4k-2}$\\
Field bound for pairs & $q>685090p^2$ & $q\ge2^{19}$\\
\bottomrule
\end{tabularx}
\end{center}
The generic and special-fibre distinction in the middle row is important in the odd-characteristic argument \cite[Lemma~2.5 and proof of Theorem~2.1]{SawinShusterman}. In both characteristics the contribution of an extra cohomological degree costs a factor $\sqrt q$, which is constant as $n$ grows. The change in the exponential Betti-number bound is more consequential.

\subsection{Error budget}
For Chowla the free coefficients occupy $D=\lceil n/4\rceil$ places before any further subdivision. The $k$ shifts together give at most $2kD$ denominators. Let $\mathcal E(y)=2y^y/(y-1)^{y-1}$ for $y>1$. At $K=2kD$ the last summand in $B(D,K)$ is within a factor polynomial in $D$ of $\mathcal E(2k)^D$. It follows that the normalized geometric estimate decays exponentially if $\mathcal E(2k)<\sqrt q$, precisely the threshold of Theorem~\ref{thm:chowla}. The strict inequality leaves room to lose a small fraction of the dimension. For each shift let $B_i$ be the polynomial in the odd coefficients given by $(f+h_i)'=B_i(T^2)$. Large powerful parts of the $B_i$ are rare, and interpolation shows that disabling many residues simultaneously is also rare. More precisely, for small $\eta>0$, take $t=\lfloor\eta D/4\rfloor$. The three bounds relative to $q^n$ have sizes
\[
 10k q^{-t/(2k)},\qquad
 4^D q^{-m},\qquad
 \sqrt q\, B(s,2kD)q^{-s/2},
 \qquad m,s\ge(1-\eta)D .
\]
Here $m$ counts prescribed evaluations and $s$ is the remaining fibre dimension. The first bound counts large repeated parts or degree losses, the second counts inactive numerators, and the third applies to all surviving fibres. Section~\ref{sec:chowla} explains why the threshold for $n$ can depend on the shifts while $\eta$ depends only on $k,q$.

For prime pairs write $f=ab$ and $f+h=cd$ in the divisor expansions of the two von Mangoldt weights. Truncate each M\"obius divisor at $L=\lfloor9n/20\rfloor$. Mixed terms use distribution in progressions to squarefree moduli, with individual error of order $(\deg a) q^{n/2}$. The sum over $\deg a\le L$ costs essentially $q^L$. Other terms for which $\deg a+\deg c\le n$ use exact residue-class counts. They give the local density product with tails of order $q^{n-L/2}$ up to powers of $n$. The part requiring new cancellation has both M\"obius divisors large and $\deg a+\deg c>n$. In terms of the complementary degrees $i=\deg b$, $j=\deg d$ we have $i+j<n$.

For $i+j>0.969n$, Fourier expansion of a residue constraint gives an extra reciprocal phase. After the sums over divisors the nominal gain per free coordinate is at least $q^{535/2062}$ and the exponential Betti cost including rounding is at most $\mathcal E(6.01)<30$. Since $30^{11}<2^{54}$ and $54/(11\cdot19)<535/2062$, the gain pays for the cost at $q=2^{19}$. For $i+j\le0.969n$, the equation for the two factorizations leaves $m=n-i-j$ coefficients before the fourth-power subdivision. Both moving factors must now be treated on the same fibre. Exceptional large squares in their derivative polynomials require a separate count. On the generic part the bound used after all losses has at most $129.4$ denominator terms per surviving coordinate in the worst range. Now $\mathcal E(129.4)<704$ and $704^2=495616<524288=2^{19}$. Thus square-root cancellation in that dimension still pays for the Betti bound. The degree summations and their polynomial factors leave an exponent saving of $1/40000000$ in the remaining divisor region. Section~\ref{sec:twins} gives the exceptional counts and numerical margins. These constants leave slack. Even the sharp exponential size of the binomial majorant at fixed ratio does not require an actual family of sheaves to attain it.

\section{Cohomological inputs}\label{sec:inputs}

We need to turn a sum of signs into traces with controlled absolute values.
There are two parts to this step. The arithmetic sign determines a sheaf
whose Frobenius traces are the summands. The size of the sum then depends on
the dimensions and degrees of its compactly supported cohomology.
We record the classical results used for this passage and for the induction
on the dimension of an arrangement. Their proofs belong to the literature
cited below. The formal development uses the StacksFrontier tier of
Axiom Math's Stacks library for the trace formula, weights, duality and
base change. The library describes that tier as written by AI agents and
kernel-checked, with human review still needed. The curve conductor formula
in the coefficient field used here is proved in the present development
from curve theory in that library.

\subsection{From signs to traces}
Write $F=\mathbb F_q$, $q=2^a$, and let $\bar F$ be an algebraic
closure. If $X$ is a separated $F$-scheme of finite type, write
$\bar X=X\times_F\bar F$. We take geometric Frobenius, the inverse of
the $q$-power automorphism of $\bar F$. A lisse sheaf is an
\'etale locally constant sheaf (at finite level), or a corresponding
continuous representation of the \'etale fundamental group (for
adic coefficients). A constructible sheaf is lisse of finite rank on
each member of a finite stratification. We write $H_c^i$ for
compactly supported \'etale cohomology. One may compute it by embedding
$X$ as an open subscheme of a proper scheme and taking ordinary cohomology
of the extension by zero. We use $\mathbb F_3$ coefficients for dimension
estimates and $\mathbb Q_3$ coefficients for Frobenius eigenvalues.

For a regular function $g$ on $X$, the equation $z^2-z=g$ gives
a finite \'etale double cover. Its group acts by translations
$z\mapsto z+e$, $e\in\mathbb F_2$. For
$R=\mathbb F_3,\mathbb Z_3$ or $\mathbb Q_3$, denote by
$\mathcal L_R(g)$ the sign summand of the pushforward of the constant
sheaf $R$ along this cover. The idempotent projecting to this summand is
$(1-\sigma)/2$, where $\sigma(z)=z+1$. At a point $x\in X(F)$,
successive squaring gives $z^q-z=\sum_{i=0}^{a-1}g(x)^{2^i}$, so the
permutation of the two roots is translation by
$\operatorname{Tr}_{F/\mathbb F_2}g(x)$. Its inverse has the same sign.
Thus for $\psi(v)=(-1)^{\operatorname{Tr}_{F/\mathbb F_2}(v)}$ we have
\[
  \operatorname{Tr}(\operatorname{Frob}_x\mid\mathcal L_{\mathbb Q_3}(g)_{\bar x})
     =\psi(g(x)).
\]
The sum of roots for $g_1,g_2$ is a root for $g_1+g_2$.
Multiplying the two translation characters therefore identifies
$\mathcal L_R(g_1+g_2)$ with
$\mathcal L_R(g_1)\otimes\mathcal L_R(g_2)$, including when one of the
double covers is disconnected.

\begin{theorem}[Trace formula and weights]\label{thm:inputs-trace}
For $X$ as above and a lisse $\mathbb Q_\ell$-sheaf $\mathcal F$,
$\ell\ne 2$, the groups $H_c^i(\bar X,\mathcal F)$ are finite
dimensional and vanish outside $0\leq i\leq 2\dim X$. We have
\[
 \sum_{x\in X(F)}\operatorname{Tr}(\operatorname{Frob}_x\mid\mathcal F_{\bar x})
  =\sum_i(-1)^i\operatorname{Tr}(\operatorname{Frob}_q\mid
                                  H_c^i(\bar X,\mathcal F)).
\]
For a finite-image rank-one sheaf, every complex absolute value of a
Frobenius eigenvalue on $H_c^i$ is at most $q^{i/2}$.
\end{theorem}
We use the Grothendieck trace formula \cite[Rapport, 3.2]{sgaFourHalf}
and Deligne's theorem on weights \cite[Th.~3.3.1]{weilTwo}. In the
application the pointwise weight is zero because all local eigenvalues
are roots of unity. The sign character has rational values, so it can be
read in each coefficient field with the same Frobenius polynomials.

Here is the precise comparison allowing us to work with dimensions over
$\mathbb F_3$. Put $M_i=H_c^i(\bar X,\mathcal L_{\mathbb Z_3}(g))$.
These are finitely generated $\mathbb Z_3$-modules. The coefficient
sequence for multiplication by $3$ gives an injection
$M_i/3M_i\hookrightarrow H_c^i(\bar X,\mathcal L_{\mathbb F_3}(g))$.
The rank of $M_i$ over $\mathbb Z_3$ is at most the dimension of its
reduction, and inverting $3$ computes
$H_c^i(\bar X,\mathcal L_{\mathbb Q_3}(g))$. This presents the
finite-level comparison as the usual coefficient exact sequence. The
formal argument identifies the rank-one sign representation on the
tower of coefficient sheaves and applies the rank inequality to the
corresponding integral cohomology module. Consequently
\[
 \left|\sum_{x\in X(F)}\psi(g(x))\right|
 \leq \sum_i q^{i/2}\dim_{\mathbb F_3}
            H_c^i(\bar X,\mathcal L_{\mathbb F_3}(g)).
\]
Indeed, the trace is the sum of the eigenvalues with their algebraic
multiplicities. This argument requires no semisimplicity. We apply it
to a principal open set in affine space, after descending the equation
of the complement and the phase to $F$.

\subsection{Passage to fibres}
For a separated finite-type map $f:X\to S$ of varieties over $\bar F$,
let $Rf_!$ denote derived direct image with proper support.
If $j:X\hookrightarrow\widetilde X$ is a compactification over $S$
with proper projection $\widetilde f$, this is $R\widetilde f_*j_!$.
For a constructible $\mathbb F_3$-sheaf $\mathcal F$ its cohomology
sheaves $R^j f_!\mathcal F$ are constructible. Proper base change
identifies the stalk at a geometric point $\bar s$ with
$H_c^j(X_{\bar s},\mathcal F)$. Composition of direct images with proper
support gives the Leray spectral sequence
\[
 E_2^{u,v}=H_c^u(S,R^v f_!\mathcal F)
 \ \Longrightarrow\ H_c^{u+v}(X,\mathcal F).
\]
For a lisse sheaf $\mathcal E$ of finite rank on $S$ the projection
formula identifies $R^v f_!(\mathcal F\otimes f^*\mathcal E)$ with
$(R^v f_!\mathcal F)\otimes\mathcal E$.
For an open $V\subset X$ and closed complement $Z$, extension by zero
and restriction give the exact sequence
\[
 \cdots\longrightarrow H_c^i(V,\mathcal F)\longrightarrow
 H_c^i(X,\mathcal F)\longrightarrow H_c^i(Z,\mathcal F)
 \longrightarrow H_c^{i+1}(V,\mathcal F)\longrightarrow\cdots .
\]
These results let us project onto the coordinate of one cluster of
parallel hyperplanes and compare the resulting family with the one
obtained by deleting the cluster. See \cite[Exp.~XII--XIV, XVII]{sgaFourIII}.

Two consequences of duality will also be used. If $X$ is smooth affine
of pure dimension $d$ over $\bar F$ and $\mathcal F$ is lisse with
$\mathbb F_3$ coefficients, Poincar\'e duality gives
\[
 H_c^i(X,\mathcal F)^\vee \simeq
 H^{2d-i}(X,\mathcal F^\vee(d)).
\]
Here $(d)$ is the $d$-fold Tate twist. Artin's affine vanishing gives
zero on the right when $2d-i>d$, hence on the left when $i<d$.
If $X$ is a smooth connected curve and $V$ is the geometric generic
fibre, this duality identifies $H_c^2(X,\mathcal F)$ up to twist with
the coinvariants of $V$ under geometric monodromy. Indeed the dual
is the space of invariant linear forms, up to twist. A nontrivial
rank-one inertia character can thus force $H_c^2$ to vanish. See
\cite[Exp.~XIV, XVIII]{sgaFourIII}.

Finally we use local acyclicity over a base curve. At a point over $s$
this says that passage in the strict local neighbourhood from the
special stalk to the geometric nearby fibre induces an isomorphism in
cohomology. A product over a field, with coefficients pulled back from
the fixed factor, is locally acyclic over the varying factor for our
torsion coefficients. This is the local product case of the
K\"unneth formula. The property is local for the \'etale topology, so
tensoring with a lisse sheaf preserves it. For a proper projection,
local acyclicity at every point of the fibre over $s$ implies that
specialization from its cohomology to nearby cohomology is an
isomorphism. This follows by applying proper base change to nearby
cycles. We apply this to the extension by zero on a projective
compactification, which requires checking the points at infinity too.
See \cite[Exp.~XV--XVII]{sgaFourIII}.

\subsection{The curve conductor formula}
Let $C$ be a smooth connected projective curve over $\bar F$ of genus
$g_C$, and let $U=C\setminus B$ for a nonempty finite set $B$ of closed
points. A lisse $\mathbb F_3$-sheaf $\mathcal V$ of rank $r$ on $U$ has
finite monodromy. Choose a finite connected Galois cover trivializing it
and a point on the normalized compactification above each $x\in B$.
The inertia group $I_0$ acts on the fibre $V$ of $\mathcal V$.
For $i\ge1$ write $I_i$ for its lower ramification groups. Thus $I_i$
consists of automorphisms $\sigma$ with
$v(\sigma(u)-u)\ge i+1$ for a uniformizer $u$ upstairs, with normalized
valuation $v(u)=1$. The Swan conductor at $x$ is
\[
 \operatorname{Sw}_x(\mathcal V)=
 \sum_{i\ge1}\frac{|I_i|}{|I_0|}\,
          \bigl(r-\dim V^{I_i}\bigr).
\]
The sum terminates when the groups become trivial. Upper numbering is
compatible with quotients, so a larger trivializing cover gives the
same conductor. Positive ramification groups are $2$-groups, and their
invariants are exact on $\mathbb F_3$-representations by averaging.

\begin{theorem}[Grothendieck--Ogg--Shafarevich]\label{thm:inputs-gos}
In this notation,
\[
 \sum_{i=0}^2(-1)^i\dim_{\mathbb F_3} H_c^i(U,\mathcal V)
   =r(2-2g_C-|B|)-\sum_{x\in B}\operatorname{Sw}_x(\mathcal V).
\]
\end{theorem}
We invoke the classical theorem \cite{gosFormula}. The certificate
proves this mod-$3$ version by trivializing on a finite cover,
computing alternating traces of deck transformations on its
compactification and passing from characters to representations by
induction and additivity. The numerical estimate for changes of
Betti numbers under an Artin--Schreier twist will be deduced from
the formula. A simple pole has Swan conductor one: in a local
parameter $t$ the polar part is $\gamma/t$ with $\gamma\ne0$. A
regular addition can be removed \'etale locally by an Artin--Schreier
translation. For $z^2-z=\gamma/t$, the upstairs parameter $u=1/z$
satisfies $t=\gamma u^2/(1-u)$. The involution sends $u$ to
$u/(1+u)$, whose difference from $u$ has valuation two. It belongs
to $I_1$ and drops out of $I_2$, as claimed.

\subsection{The squarefree progression estimate}
The twin-prime argument also needs a multiplicative character estimate.
It occurs after expanding a divisor sum, when a von Mangoldt weight must
be averaged in one invertible residue class. Although the sign of a
polynomial is additive in the preceding sheaf construction, the auxiliary
characters here are multiplicative.

\begin{proposition}\label{prop:inputs-ap}
Let $C\in F[T]$ be squarefree and monic of degree $d\ge1$ and let $\chi$
be a nonprincipal character of $(F[T]/C)^\times$, extended by zero on
nonunits. For every $n\ge1$,
\[
 \left|\sum_{\substack{f\ {\rm monic}\\\deg f=n}}
               \Lambda(f)\chi(f)\right| \le (d-1)q^{n/2}.
\]
\end{proposition}

\begin{proof}
Over a splitting field of $C$, the Chinese remainder theorem expresses
$\chi$ as a product of characters of linear evaluations. This gives a
Kummer sheaf on a punctured line. Bounds for its Frobenius traces in
all extension degrees will bound the reciprocal roots of the original
Dirichlet polynomial, and its degree will provide the constant $d-1$.

Write $M_n$ for the sum in the proposition. The formal Euler product
\[
 L(u,\chi)=\sum_{f\ {\rm monic}}\chi(f)u^{\deg f}
       =\prod_P(1-\chi(P)u^{\deg P})^{-1}
\]
follows from unique factorization. In degree $n\ge d$ every residue
class occurs among the monic polynomials equally often, so the
coefficient vanishes. The constant term is one, and we can write
$L(u,\chi)=\prod_{j=1}^h(1-\alpha_j u)$ with $h\le d-1$.
Taking the logarithmic derivative gives $M_n=-\sum_j\alpha_j^n$.

Let $E/F$ be a splitting field of $C$ of degree $s$ and set $Q=q^s$.
Extend $\chi$ to the character $\chi_E$ on $E[T]/C$ by composing
with the norm, defined by multiplying all $s$ conjugates. This norm
surjects on units. Indeed each residue field of $F[T]/C$ splits
after tensoring with $E$ into a product of copies of $E$, and one
may vary a single coordinate in the orbit above each prime and use
surjectivity of the finite-field norm. Hence $\chi_E$ is nonprincipal.
The corresponding sums satisfy $M_m(E,\chi_E)=M_{sm}$. To see this,
a prime $P$ of degree $e$ splits over $E$ into $v=(e,s)$ primes of
degree $e/v$, each of norm polynomial $P^{s/v}$. A term involving
$P$ occurs exactly when $e/v$ divides $m$, equivalently $e$ divides
$sm$. The $v$ weights $e/v$ then sum to $e$, and their common
character factor is $\chi(P)^{sm/e}$.

Write $C=\prod_j(T-b_j)$ over $E$. Fix a faithful character $\theta$ of
$E^\times$ and write $\chi_E(f)=\theta(\prod_j f(b_j)^{e_j})$ for
$(f,C)=1$. On $U=\mathbb A^1_E\setminus\{b_j\}$ the function
$G(x)=\prod_j(b_j-x)^{e_j}$ is a unit. The cover $y^{Q-1}=G(x)$
is a torsor under $E^\times$. Choose the character or its inverse so
that the geometric Frobenius trace is $\theta(N(G(x)))$, where $N$
is the norm to $E$ of the residue field of $x$. Indeed if its degree
is $e$, arithmetic Frobenius multiplies a root by
$G(x)^{(Q^e-1)/(Q-1)}$. At the closed point belonging to a monic
irreducible $P$, $N(b_j-x)=P(b_j)$, so the trace is $\chi_E(P)$.
We use an auxiliary prime invertible in $E$ and view the roots of
unity in an algebraic closure of its coefficient field.

This sheaf is geometrically nonconstant. Otherwise its character would
factor through the constants, giving a scalar $\lambda$ such that
$\chi_E(P)=\lambda^{\deg P}$ for every monic prime coprime to $C$.
By multiplication the identity holds for every coprime monic
polynomial. Choose a polynomial $r$ representing a unit with
$\chi_E(r)\ne1$ and take $m$ large. The monic polynomials
$CT^m+r$ and $CT^m+1$ have the same degree and different character
values, a contradiction. It follows from the coinvariant description
that $H_c^2$ vanishes. The open curve also has $H_c^0=0$, since a
nonzero lisse section has no proper support there. The trace formula
over the extensions of $E$ now gives $|M_m(E,\chi_E)|\le B Q^{m/2}$
for every $m\ge1$, where $B=\dim H_c^1$ is fixed. In this trace formula
a point over $E$ of degree $e\mid m$ contributes $e$ times the
$m/e$-th power of its Frobenius trace, exactly the prime-power sum.

It remains to discard the constant $B$. The bounds on all
$\sum_j(\alpha_j^s)^m$ imply $|\alpha_j^s|\le q^{s/2}$. For clarity,
the generating function of these sums is
\[
 \sum_{m\ge1}\sum_j(\alpha_j^s)^m z^m
       =\sum_j\frac{\alpha_j^s z}{1-\alpha_j^s z}.
\]
The left side converges on $|z|<q^{-s/2}$, while on the right a nonzero
$\alpha_j^s$ gives a pole at its reciprocal. Equal values contribute
with positive multiplicity and cannot cancel. This analytic
presentation replaces the coefficientwise power-sum estimate in the
formal proof. The triangle inequality gives
$|M_n|\le hq^{n/2}\le(d-1)q^{n/2}$.
\end{proof}

\section{The sign of a polynomial on a fourth-power fibre}\label{sec:algebra}

The geometric estimate requires a character of a rational function whose
poles have known locations and orders. We obtain this function by computing
the sign of Frobenius on the roots twice. The computation at the roots of
the polynomial gives its M\"obius value. Transferring the computation to the
roots of its derivative lets us keep the pole locations fixed as the
polynomial varies.

\subsection{The root invariant}

Berlekamp introduced the root invariant used here \cite{Berlekamp}. Carmon used its trace to study polynomial correlations in even characteristic \cite{Carmon}. Write $F=\mathbb F_{2^a}$, $q=2^a$, $\overline F$ for an algebraic closure,
and $\psi(x)=(-1)^{\operatorname{Tr}_{F/\mathbb F_2}(x)}$ for $x\in F$.
We use $\wp(x)=x^2+x$. In particular $\psi(x^2)=\psi(x)$ and
$\psi(\wp(x))=1$ for $x\in F$. When an expression is calculated in
$\overline F$, we will check descent to $F$ before applying either identity.

\begin{proposition}[Berlekamp's formula]\label{prop:berlekamp}
Let $f\in F[T]$ be monic and squarefree of degree $n$, with roots
$\alpha_1,\dots,\alpha_n$ in $\overline F$. Its Berlekamp discriminant
and M\"obius value satisfy
\[
 \delta(f)=\sum_{i<j}\frac{\alpha_i\alpha_j}{(\alpha_i+\alpha_j)^2}\in F,
 \qquad \mu(f)=(-1)^n\psi(\delta(f)).
\]
\end{proposition}

\begin{proof}
The parity of the permutation of the roots is encoded by an element whose
value changes by one each time two indices are interchanged. Applying
$\wp$ removes the choice of ordering, and the absolute trace recovers the
parity. Put $b=\sum_{i<j}\alpha_i/(\alpha_i+\alpha_j)$. Term by term,
$\wp(b)=\delta(f)$. The latter is symmetric and hence fixed by
$q$-power Frobenius. If $\pi$ is the Frobenius permutation, the two
orientations of an unordered pair contribute fractions adding to one.
Comparison in the original order gives
$b^q+b=\#\{(i,j):i<j,\ \pi(i)>\pi(j)\}$ in $\overline F$.
On summing the conjugate powers $2^j$ of $b^2+b$ for $0\le j<a$,
the intermediate terms cancel and yield $b^q+b$.
Thus $\psi(\delta(f))=\operatorname{sgn}(\pi)$. The cycles of $\pi$
are the root sets of the irreducible factors. Indeed an orbit product
has coefficients fixed by Frobenius, hence belongs to $F[T]$, and
is the minimal polynomial of any of its roots. If there are $s$ factors,
the sign is $(-1)^{n-s}$ and $\mu(f)=(-1)^s$.
\end{proof}

\subsection{A rational function with the same invariant}

For $j\ge0$ write $f_j$ for the $j$th Hasse derivative,
defined by $f(T+Z)=\sum_j f_j(T)Z^j$. Thus $f_0=f$ and $f_1=f'$.
For a rational function $G$ let $[T^{-1}]G$ denote its Laurent
coefficient at infinity. By partial fractions this equals the sum,
over all finite poles $t$, of $[(T-t)^{-1}]G$. Polynomial terms contribute
zero. In particular $[T^{-1}]A/B$ for $\deg B>0$ is the coefficient
of degree $\deg B-1$ in the remainder of $A$ modulo $B$, divided by
the leading coefficient of $B$.

\begin{proposition}\label{prop:hasse-residue}
For monic squarefree $f$ of positive degree $n$, put
$N=T^3(f_2^3+f_1 f_2 f_3)$. Choose $V$ with $fV\equiv N\bmod f_1^2$.
Then
\[
 \delta(f)=\binom n2+\binom n4+
     [T^{-1}]\frac{N}{ff_1^2}+[T^{-1}]\frac{V}{f_1^2}.
\]
The two binomial coefficients are read in $F$.
\end{proposition}

\begin{proof}
We express a simple-pole coefficient at a root of $f$ in terms of all
the other roots. The terms involving two indices give the Berlekamp
discriminant, while the terms involving four distinct indices sum to
a constant by interpolation.

Fix a root $s$. For $j\ge0$ let $e_j$ be the elementary symmetric
function of degree $j$ of the numbers $(s+t)^{-1}$ for the other
roots $t$, with $e_0=1$. Dividing $f(s+Z)$ by $Z f_1(s)$ gives
$\prod_{t\ne s}(1+Z/(s+t))$, so that $f_{j+1}(s)/f_1(s)=e_j$.
With $p_3=\sum_{t\ne s}(s+t)^{-3}$, Newton's identity in
characteristic two reads $e_1^3+e_1e_2=p_3+e_3$.
Consequently the local coefficient of $N/(ff_1^2)$ at $s$ is
$s^3(p_3+e_3)$. On summing the $p_3$ terms, the two orders of the
pair $\{s,t\}$ give
\[
 \frac{s^3+t^3}{(s+t)^3}=1+\frac{st}{(s+t)^2}.
\]
For each four-element set $U$ of roots the $e_3$ terms contribute
$\sum_{s\in U}s^3/\prod_{t\in U\setminus\{s\}}(s+t)=1$, by taking the
coefficient of $T^3$ in the Lagrange interpolation of $T^3$ on $U$.
Thus summing the local coefficients over just the roots of $f$ gives
$\binom n2+\delta(f)+\binom n4$.

Since $f$ is squarefree it is invertible modulo $f_1^2$. A choice of $V$
as in the statement makes $N/(ff_1^2)-V/f_1^2$ regular at every zero
of $f_1$. The finite coefficients of the difference are now exactly those
already summed. Subtraction and addition agree in $F$.
\end{proof}

\subsection{The untwisted fibre}

Write $r=A(T^2)+TB(T^2)$. In these coordinates $r'=B(T^2)$.
The parameter used in the calculation is
\[
 \Phi(w)=w(T^2)^2=\sum_j w_j^2T^{4j}\qquad
 (w(U)=\textstyle\sum_jw_jU^j).
\]
Coefficientwise Frobenius is bijective on $F$, so these are precisely
the polynomials supported on powers $T^{4j}$. We have
$\Phi(w)(T+Z)\equiv\Phi(w)(T)\bmod Z^4$.
All three Hasse derivatives entering $N$ therefore stay fixed on the
fibre $f=r+\Phi(w)$. An arbitrary square has zero ordinary derivative,
but its second Hasse derivative can be nonzero, as $T^2$ illustrates.

Factor $B=cSR$ with $c\in F^\times$, $S$ the product of monic factors
of multiplicity exactly one and $R$ the product of the remaining
irreducible powers, each with its full multiplicity. Take $D=\lceil n/4\rceil$
for $n=\deg r>0$. Put $e=0$ for odd $n$ and $e=n/2-\deg B$ for even $n$.
We use $\deg 0=-\infty$ and $x_+=\max(x,0)$.

\begin{proposition}\label{prop:four-fibre}
Suppose $r$ is monic, $B\ne0$, $R\mid Q$, $\deg w_0<D$, and
$\gcd(r+\Phi(w_0),R(T^2))=1$. On the subfamily
$w=w_0+Qv$, $\deg Qv<(D-e)_+$, there is a fixed $\epsilon\in\{-1,1\}$
with the following property. For each root $\beta$ of $S$ set
\[
 t^2=\beta,\qquad u_\beta^2=r(t),\qquad
 \gamma_\beta^2=r_2(t)^3/r_3(t)^2 .
\]
The square roots are unique in $\overline F$. Then $f=r+\Phi(w)$
is monic of degree $n$. Its M\"obius value vanishes if a denominator
$w(\beta)+u_\beta$ vanishes. Else
\[
 \mu(f)=\epsilon\,\psi\left(\sum_{S(\beta)=0}
                \frac{\gamma_\beta}{w(\beta)+u_\beta}\right).
\]
\end{proposition}

\begin{proof}
We show that all variable terms in the residue calculation come from
simple roots of $S$ and expand through order three at each such point.
At a multiple root it is enough to fix a congruence class. We must also
control the Laurent coefficient at infinity, since the denominator there
still contains $f$.

The degree restriction gives $\deg\Phi(w)<n$. We have
$f'=B(T^2)$, $f(t)=(w(\beta)+u_\beta)^2$ at $t^2=\beta$ a root of
$S$, and $f\equiv r+\Phi(w_0)\bmod R(T^2)^2$. Thus $\gcd(f,f')=1$
exactly when all the denominators are nonzero. Assume this from now on.
At the roots of $R(T^2)$ the polar part of $N/(ff_1^2)$ is fixed,
since $f$ is fixed modulo $R(T^2)^2$ and is a unit there.

At infinity $\deg N\le3n-3$ (for $n=1$ the numerator vanishes).
For odd $n$, $\deg f_1=n-1$, so the reciprocal denominator begins
in degree $-(3n-2)$ with fixed leading coefficient. This fixes the
coefficient of $T^{-1}$. For even $n$ write $n=2d$ and
$\deg B=d-1-g$, so $e=g+1$. Then $\deg f_1=n-2-2g$.
If two parameters differ by $h\ne0$ with
$\deg h<D-g-1$, then $\deg\Phi(h)\le n-5-4g$. For the corresponding
polynomials $f,\tilde f$, the difference of the fractions has numerator
$N\Phi(h)$ and denominator $f\tilde f f_1^2$. The degree of the
numerator is at most $4n-8-4g$ and that of the denominator is
$4n-4-4g$. Its coefficient of $T^{-1}$ is zero.

At a root $\beta$ of $S$, put $z=T-t$, $b=f(t)$, $h=r_2(t)$,
$j=r_3(t)$. Here $j=B'(\beta)\ne0$ since
$f_1(t+z)=B(\beta+z^2)=jz^2+O(z^4)$. Modulo $z^4$ we have
\[
 f=b+hz^2+jz^3,\quad f_2=h+jz,\quad f_3=j,\quad
  (f_1/z^2)^2=j^2.
\]
The Hasse expansions follow from
$[z^i] f_m(t+z)=\binom{i+m}{m}f_{i+m}(t)$. Hence the local coefficient
of $N/(ff_1^2)$ is
\[
 [z^3]\frac{(t+z)^3(h^3+h^2jz)}{j^2(b+hz^2+jz^3)}
   =\frac{h^3}{j^2b}+\wp\left(\frac{t h^2}{jb}\right).
\]
The leading term on the right is $(\gamma_\beta/(w(\beta)+u_\beta))^2$.
The parameters $t,u_\beta,\gamma_\beta$ are defined by unique square
roots, so every term respects the action of Frobenius on the root
index. Each sum over the full set of roots is in $F$. In particular
the sum of the $\wp$ terms has trace zero, and tracing the sum of the
squares gives the trace of the indicated phase. Proposition~\ref{prop:hasse-residue}
leaves only the binomial terms, the coefficient at infinity, and the
residues over $R$. All are constant on the subfamily and determine
$\epsilon$ together with $(-1)^n$.
\end{proof}

\begin{remark}[Finite-field checks]\label{rem:field-checks}
Trial division gives the M\"obius sign independently of the root
invariant. Over $\mathbb F_4$ and $\mathbb F_8$ we compared the two
for every squarefree monic of degrees one through three, respectively
$64$ and $512$ polynomials, finding agreement throughout. We also
checked all $q^3$ quintics $T^5+T^3+bT^2+c^2+d^2T^4$ for
$b,c,d\in\mathbb F_q$ in each field. Here $B(U)=U(U+1)$, the coefficient
at infinity is zero and the fixed sign is $-\psi(1)$. The two pole
coordinates test $w(0)$ and $w(1)$ for $w=c+dU$. All signs agreed,
including the $28$ and $120$ zero values respectively.
\end{remark}

\subsection{Fibres in an arithmetic progression}

For the twin-prime decomposition the parameter varies in a fixed residue
class. Its modulus $M$ can have repeated factors. An extra term involving
the fourth Hasse derivative will account for the zeros of $M$. We give
the details since replacing the ordinary derivative by the numerator of
$(r/M)'$ changes the pole calculation at those zeros.

Let $r,M$ be coprime and monic, with $m=\deg r-\deg M>0$ odd. The
derivative $(Mr)'$ has only even powers and leading term
$T^{\deg r+\deg M-1}$, so write $(Mr)'=Q(T^2)$ with $Q$ monic.
In an algebraic closure take $G$ to be the product of $U-\beta$ over
the simple roots $\beta$ of $Q$ for which $M(\sqrt\beta)\ne0$, and
write $J=Q/G$. Both polynomials are defined over $F$. The zeros of
$M$ of multiplicity one are disjoint from the zeros of $(Mr)'$, since
$r$ is a unit at each of them. At every zero of $M$ of multiplicity
at least two, $(Mr)'$ vanishes and its multiplicity is even. Thus all
such zeros occur among the roots of $J(T^2)$. These observations also
give a factorization over $F$ without adjoining any roots.

\begin{proposition}\label{prop:twisted-fibre}
Fix $J\mid Q_0$ and $\gcd(r+M\Phi(w_0),J(T^2))=1$. For
$w=w_0+Q_0v$ with $\deg w<\lceil m/4\rceil$, put $f=r+M\Phi(w)$.
For $G(\beta)=0$ write $t^2=\beta$, $u_\beta^2=r(t)/M(t)$ and set
\[
 P^*=rM^3,\qquad
 \gamma_\beta^2=\frac{P^*_2(t)^3}{P^*_3(t)^2 M(t)^4}.
\]
Then $f$ is monic of degree $\deg r$. If $w(\beta)+u_\beta=0$ at
any such $\beta$, then $\mu(f)=0$. Otherwise
\[
 \mu(f)=\epsilon\,\psi\left(\sum_{G(\beta)=0}
                \frac{\gamma_\beta}{w(\beta)+u_\beta}\right)
\]
with $\epsilon\in\{1,-1\}$ independent of $v$. The numerator
$\gamma_\beta$ vanishes precisely when $(M r_2+M_2r)(t)=0$.
\end{proposition}

\begin{proof}
Multiply $f$ by $M^3$ so that the variation becomes a fourth power.
The resulting polynomial can have multiple roots, and the residue
formula must now distinguish the roots of $f$, the simple roots of
$M$, and the roots above the two factors of $Q$. We use local
Laurent coefficients below. The formal proof computes these by
polynomial congruences and combines cross terms using the Berlekamp
discriminant of $f$ times the product of the odd-multiplicity factors
of $M$. We evaluate the trace of the same cross terms directly.

The degree assertion follows from $4\deg w<m$. Since $(Mf)'=Q(T^2)$
and $f$ is coprime to $M$, its multiple roots occur exactly where
$f=Q(T^2)=0$. The congruence modulo $J(T^2)^2$ excludes the roots of $J(T^2)$.
At every remaining candidate $t$ we have
$f(t)=M(t)(w(\beta)+u_\beta)^2$. Assume $f$ squarefree. Put
$P=fM^3=P^*+M^4\Phi(w)$. Then $P_j=P^*_j$ for $1\le j\le3$,
and $P_1=M^2Q(T^2)$. By comparing coefficients through degree two
in $(rM^3)(T+Z)$ we get
\[
 P_2^*=M^2(Mr_2+M_2r)+M M'\,(Mr)' .
\]
At a root of $G(T^2)$ the last term vanishes. Also $P_1$ has order
exactly two there, hence $P^*_3(t)\ne0$. This proves the criterion
for $\gamma_\beta=0$.

Consider the rational function
\[
 \mathcal R=\frac{T^3 K}{P P_1^2},\qquad
 K=P_2^3+P_1P_2P_3+P_1^2 P_4 .
\]
At infinity $T^3P_4/P$ has coefficient of $T^{-1}$ equal to
$\binom{\deg P}4$ by degree and monicity. The remaining part is
constant at this coefficient by the odd-degree calculation in
Proposition~\ref{prop:four-fibre}, since $\deg P=m+4\deg M$ is odd
and the three lower derivatives are fixed. At any good root
$t=\sqrt\beta$, $P(t)=M(t)^4 (w(\beta)+u_\beta)^2\ne0$, and the
term $T^3P_4/P$ is regular. The computation modulo $(T-t)^4$
in that proposition therefore gives
$(\gamma_\beta/(w(\beta)+u_\beta))^2$ plus an element $\wp(y_\beta)$,
with $y_\beta$ equivariant under Frobenius.

We verify that the poles over $J$ have constant principal parts.
Work at a root $t$ of $J(T^2)$, with local order $\nu$. Write
$e=\nu(M)$ and $b=\nu(Q(T^2))\ge2$, so $e=0$ or $e\ge2$.
Both $f$ and the base polynomial $f^{(0)}=r+M\Phi(w_0)$ are units.
Use $\Delta$ for the difference from the base point at this place.
We have
\[
 \nu(P)=3e,\quad \nu(P_1)=2e+b,\quad
 \nu(\Delta P)\ge4e+2b,\quad \nu\bigl(\Delta(P^{-1})\bigr)\ge 2b-2e.
\]
Indeed $\Delta P=M^4\Phi(Q_0v)$ and
$J(T^2)^2\mid\Phi(Q_0v)$. We claim
$\nu(P_2^3+P_1P_2P_3)\ge6e$. This is immediate when $e=0$.
Otherwise the displayed formula for $P_2^*$ gives $\nu(P_2)\ge2e$,
while $\nu(P_3)\ge3e-3$ since a third Hasse derivative lowers a
vanishing order by at most three. The claim follows from $e+b\ge3$.
Hence the change of the part of $\mathcal R$ containing only the
three fixed derivatives has order at least
$6e+(2b-2e)-2(2e+b)=0$. For $P_4/P$, use
$\nu(\Delta P_4)\ge4e+2b-4$ and $\nu(P_4^{(0)})\ge3e-4$.
Both $\Delta P_4/P$ and $P_4^{(0)}\Delta(P^{-1})$ have order at
least $e+2b-4\ge0$. This proves constancy.

It remains to determine the residues at the zeros of $P$. Call the set
of roots of $f$ $A$, the set of roots of $M$ of multiplicity one $B$,
and the set of roots of $M$ of odd multiplicity at least three $C$.
The roots in $C$ have already been included in the calculation over
$J$. If $H(x)\ne0$, define $p_3(H,x)$ to be the sum of $(x+y)^{-3}$
over the roots $y$ of $H$ counted with multiplicity. The elementary
symmetric polynomial identity used above gives
\[
 p_3(H,x)=(H_1/H)^3+(H_1/H)(H_2/H)+H_3/H
 \quad\hbox{at }x .
\]
At $x\in A$ take $H=P/(T-x)$. Since $P_{i+1}(x)=H_i(x)$ and
$P_1(x)=H(x)$, the simple-pole coefficient of $\mathcal R$ is
$x^3p_3(H,x)$. In this sum the roots other than $x$ occurring with
odd multiplicity are $(A\setminus\{x\})\cup B\cup C$.

At $x\in B$ put $z=T-x$, $P=z^3H$ and
$H(x+z)=\sum h_j z^j$, $h_0\ne0$. The denominator has order seven.
For clarity the terms needed for the coefficient of $z^{-1}$ are
\[
 \begin{split}
  K &\equiv h_0^2h_1 z^4 + h_0^2h_3 z^6\pmod {z^7},\\
  P P_1^2/z^7 &\equiv h_0^2(h_0+h_1 z+h_2 z^2)\pmod {z^3}.
 \end{split}
\]
Indeed $P_1=h_0z^2+h_2z^4+h_4z^6+O(z^7)$,
$P_2=h_0z+h_3z^4+h_4z^5+O(z^7)$, $P_3=h_0+O(z^4)$,
and $P_4=h_1+h_2z+h_3z^2+O(z^3)$ by the Hasse coefficient formula.
Dividing and multiplying by $(x+z)^3$ gives local coefficient
$x^3p_3(H,x)+\wp(xh_1/h_0)$. The roots of $H$ of odd multiplicity
are $A\cup(B\setminus\{x\})\cup C$.

Sum these contributions over $A$ and $B$. Terms with two distinct
indices in $A$ give $\binom{\#A}2+\delta(f)$ by the pair identity.
Terms indexed entirely by the fixed sets $B,C$ are constant. A pair
$(x,y)\in A\times B$ contributes $1+xy/(x+y)^2$.
Its nonconstant-looking part is $\wp(x/(x+y))$. The sum of the
arguments of $\wp$ over $A\times B$ is invariant under Frobenius,
so the sum of these terms has absolute trace zero. For
$(x,y)\in A\times C$ only the term $x^3/(x+y)^3$ was counted.
Add its reverse $y^3/(x+y)^3$. For each $y\in C$ the sum of reverse
terms is $y^3p_3(f,y)$, a constant on the subfamily, since $f$ and
$f^{(0)}$ agree modulo $(T-y)^4$ there. Indeed their difference is
$M\Phi(Q_0v)$ and $y$ lies over $J$. The completed pairs now have
constant total trace by the same argument. Finally the correction
terms at $B$ are again a sum of $\wp$ of conjugate quantities and
have trace zero.

The finite poles just considered exhaust the zeros of $PP_1^2$.
Equality of their summed coefficients with the coefficient at
infinity therefore gives
$\operatorname{Tr}(\delta(f))=
\operatorname{Tr}(\sum_\beta\gamma_\beta/(w(\beta)+u_\beta))$
up to an additive constant in $\mathbb F_2$. Every sum traced
here descends by Frobenius invariance. The sign formula follows from
Proposition~\ref{prop:berlekamp}.
\end{proof}

A second variation will detect the vanishing numerators in this
formula. If $W_2(r,M)=Mr_2+M_2r$, replacement of $r$ by
$r+MT^2\Phi(v)$ leaves $(Mr)'$ fixed and adds $M^2\Phi(v)$ to $W_2$.
Indeed $T^2\Phi(v)$ has ordinary derivative zero and second Hasse
derivative $\Phi(v)$. The product rule cancels the two terms involving
$M_2M$ in the difference of the Wronskians.

\section{Artin--Schreier sums on arrangement complements}\label{sec:geometry}

We estimate the sum on a fourth-power fibre. Each geometric pole excludes a hyperplane from the space of coefficients, and the sign on the remaining points is the trace of an Artin--Schreier character. There are two tasks. One is to find the largest possible cohomological degree, which determines the power of the field size. The other is to bound the sum of the dimensions of the cohomology groups, which determines the constant multiplying that power.

\subsection{The complement and the character}

Let $\Omega$ be an algebraically closed field of characteristic two. In affine $D$-space take nonzero affine linear polynomials $L_1,\ldots,L_K$, allowing repetitions and nonzero constants, and scalars $\gamma_j\in \Omega$. Set
\[
 U=\{x:\textstyle\prod_j L_j(x)\ne0\},\qquad
 g=\sum_{j=1}^K\gamma_j/L_j\in\Gamma(U,\mathcal O_U).
\]
Write $\mathcal L_g=\mathcal L_{\mathbf F_3}(g)$ for the sign sheaf of Section~\ref{sec:inputs}. It has rank one, tensor products add phases, and a constant phase gives the constant character over $\Omega$. We use $h^i_c$ for the dimension of compactly supported geometric cohomology and $b_c$ for its total dimension.

For the vanishing argument, write $L_j=n_m\cdot x+u_j$ when $j$ lies in cluster $m$. A cluster is a specified group with a common nonzero normal vector. Put
\[
 R_m(c)=\sum_{j\text{ in }m,\ u_j=c}\gamma_j .
\]
Call $m$ active when some $R_m(c)$ is nonzero. The independence hypothesis is that every set of at most $D$ cluster normals is linearly independent. General affine position means that at any point of $\mathbb A^D$ at most $D$ different clusters have a hyperplane through that point. The definition counts clusters even at places where the coefficients cancel. A denominator with zero coefficient still cuts a hyperplane out of $U$.

\begin{proposition}\label{prop:geo-van}
Assume the independence hypothesis. For $D\ge1$, if at least $D-1$ clusters are active, then $H^i_c(U,\mathcal L_g)=0$ outside degrees $D,D+1$. In general affine position, if at least $D$ clusters are active, only degree $D$ can occur.
\end{proposition}

\begin{proof}
We prove the two assertions together by slicing over a line. In a generic slice the hyperplanes are in general affine position, since every intersection of hyperplanes from $D$ distinct clusters is already a point. To obtain the sharper assertion we slice along a cluster with a genuine pole. Its character is ramified at that pole, and we show that the rest of the direct image is unramified there. This removes the last possible cohomology group.

The complement $U$ is smooth affine of dimension $D$. Affine vanishing and Poincar\'e duality give $H^i_c=0$ for $i<D$ for any lisse sheaf of finite rank on $U$. There is no cohomology above $2D$. In dimension zero the single-degree assertion follows at once. In dimension one only $H^2_c$ remains to be considered for the sharper assertion. At a point where a cluster is active, general affine position excludes all other clusters, so $g$ has a simple pole. No element $z$ in the fraction field of the strict henselization at that point can satisfy $z^2-z=g$, since a pole of $z$ gives a pole of even order in $z^2-z$. The local quadratic character is nontrivial. The geometric generic stalk therefore has zero coinvariants under geometric monodromy, which gives $H^2_c=0$ by curve duality.

Write $d=D-1\ge1$ and assume both assertions in dimension $d$. For the two-degree assertion choose a nonzero linear form $t$ outside the spans of all sets of at most $d$ cluster normals. This is possible since $\Omega$ is infinite and each span is proper. After restriction to $\ker t$, every set of at most $d$ normals remains independent. On a fibre of $t$ the different constants within a single cluster change by the same translation, so activity within the specified cluster persists. For $d=1$ two clusters can acquire proportional normals, and we keep their labels. On all but finitely many fibres, no point belongs to hyperplanes of more than $d$ clusters. Indeed, any $d+1$ such clusters determine at most one point for each choice of a hyperplane in each of them. Projecting these points excludes just finitely many values of $t$.

For $p:U\to\mathbb A^1$ the stalk of $R^j p_!\mathcal L_g$ is the cohomology of the geometric fibre by compact-support base change. The same linear-independence argument applies over an algebraic closure of the function field of the base. Each fibre has at least $d$ active clusters, so the two-degree assertion in dimension $d$ leaves rows $j=d,d+1$ only, and the sharper assertion shows that row $d+1$ has finite support. In the compact-support Leray spectral sequence
\[
 H^i_c(\mathbb A^1,R^j p_!\mathcal L_g)\ \Longrightarrow\
 H^{i+j}_c(U,\mathcal L_g)
\]
the base has cohomological dimension two, and a finite-support sheaf has zero cohomology in positive degrees. Thus the largest possible total degree is $d+2=D+1$.

For the sharper assertion, take an active cluster and use its normal coordinate as $t$. Remove its hyperplanes from the list temporarily. Write $P(t)$ for the sum of $\gamma_j/(t+u_j)$ over that cluster, and $\widetilde g$ for the sum from the remaining clusters. The remaining open $\widetilde U$ maps to the whole line by $\widetilde p$. The original family is the restriction to the open line $B$ obtained by deleting the chosen cluster values $t=-u_j$, with the additional factor $\mathcal L_P$ pulled back from $B$. The other cluster normals stay independent in sets of at most $d$ on $\ker t$, by adjoining the chosen normal before restriction. At least $d$ remaining clusters are active. As above, generic fibres are in general affine position, and all fibres over $B$ satisfy the two-degree assertion. Put $M_j=R^j\widetilde p_!\mathcal L_{\widetilde g}$. The projection formula gives the direct-image sheaves on $B$ as $M_j|_B\otimes\mathcal L_P$. Only rows $d,d+1$ can survive there, and row $d+1$ has finite support. To remove total degree $d+2$ it suffices to prove
\[
 H^2_c(B,M_d|_B\otimes\mathcal L_P)=0 .
\]

Choose a value $t_0$ at which $P$ has a simple pole. We verify that the local inertia at $t_0$ acts trivially on the geometric generic stalk of $M_d$. Choose affine coordinates $(t,y)$ with $y\in\mathbb A^d$ and write the remaining denominators as
\[
 L_j=a_m t+b_m\cdot y+u_j
\]
for $j$ in cluster $m$. Compactify the $y$-space to $\mathbb P^d$ over the line and extend the remaining sheaf by zero. At a finite point over $t_0$, at most $d$ remaining clusters meet, since the original hyperplane $t=t_0$ also passes through that point. Their $b_m$ are independent. Solve $b_m\cdot v=-a_m$ for these clusters. Substituting $y+v(t-t_0)$ for $y$ makes all their denominators independent of $t$. Shrink around the point so that the denominators of the other clusters are invertible. The resulting sheaf extended by zero is the pullback of a sheaf on the $y$-space tensored with the Artin--Schreier character of a regular function. The latter is \'etale-locally trivial.

At a point at infinity, write its direction as $w$ in a chart $w_s=1$. Use coordinates $z=1/y_s$, $w_i=y_i/y_s$ for $i\ne s$. The homogenized denominators are
\[
 B_j=b_m\cdot w+(a_m t+u_j)z,\qquad L_j^{-1}=z/B_j .
\]
The clusters through the point satisfy $b_m\cdot w=0$. There are at most $d-1$ of them, by independence. Their vectors with the $s$th coordinate suppressed are independent as well. Indeed, a linear combination supported in coordinate $s$ pairs to zero with $w$, hence has zero $s$th coefficient. We can therefore choose $v_s=0$ and $b_m\cdot v=-a_m$ for these clusters. Substituting $w+v(t-t_0)z$ for $w$ fixes $z$ and makes each of their $B_j$ independent of $t$. The removed locus $z=0$ is also independent of $t$. The other $B_j$ are invertible near the point, and their $z/B_j$ are regular there. Again the sheaf is a pullback from the fibre tensored with an \'etale-locally trivial twist.

A product projection is locally acyclic relative to a sheaf pulled back from its first factor. For the finite coefficients here this follows from relative K\"unneth applied over the strict local base with second factor the geometric generization~\cite[Tag 0F1J]{StacksProject}. Local acyclicity is \'etale local and is preserved by a locally constant rank-one twist. Thus there are zero vanishing cycles along the entire proper fibre at $t_0$. Proper base change for nearby cycles gives an isomorphism from the special stalk of $R\widetilde p_!\mathcal L_{\widetilde g}$ to its geometric generic stalk over the strict local trait. This map is equivariant for inertia, acting trivially on its source. In particular inertia acts trivially on $(M_d)_{\bar\eta}$.

Constructibility of $R\widetilde p_!$ gives a dense open of $B$ on which $M_d$ is lisse~\cite[Tag 0GL0]{StacksProject}. On this open the generic stalk twisted by $\mathcal L_P$ has a local inertia element acting by $-1$, by the simple-pole argument in dimension one. Its coinvariants are zero and so is its $H_c^2$. Adding the finitely many remaining points preserves $H^2_c$ by the open--closed sequence. This proves the sharper assertion and closes the induction.
\end{proof}

\subsection{The cost of a simple pole on a curve}

Adding one hyperplane adds a character pulled back from a punctured line. We must control the change in cohomology after tensoring an arbitrary direct-image sheaf with that character. The contribution of top cohomology in the following inequality will account for the possible differentials over the base curve.

\begin{lemma}\label{lem:geo-twist}
Let $M$ be a constructible $\mathbf F_3$-sheaf of generic rank $r$ on $\mathbb G_m$ over $\Omega$. For $\gamma\in \Omega^\times$ put $M'=M\otimes \mathcal L_{\gamma/t}$. Write $h_i=h_c^i(\mathbb G_m,M)$, and similarly $h'_i$. Then
\[
 h'_0=h_0,\qquad h'_1+h'_2+h_2\le h_1+r .
\]
\end{lemma}
\begin{proof}
On a dense open where $M$ is lisse the difference of the two Euler characteristics is a difference of Swan conductors at zero. A bound on this difference alone would lose two copies of the twisted top cohomology. We retain the coinvariants of the twisted representation when estimating its conductor. The punctual part of a constructible sheaf then contributes equally to the two sides.

Choose a connected dense open $V\subset\mathbb G_m$ on which $M$ is lisse and a connected finite \'etale Galois cover of $V$ on which both $M|_V$ and $\mathcal L_{\gamma/t}|_V$ become constant. Such a cover exists because both sheaves have finite monodromy. Let $G$ be its group. Let $E$ be the representation for $M$, $\xi$ the quadratic character and $E'=E\otimes\xi$. Write $\mathrm{Sw}$ for the Swan conductor at zero. At all other points outside $V$ the rational function $\gamma/t$ is regular, so twisting preserves the conductor there. At zero the equation $y^2-y=\gamma/t$ has a single lower break at one. Indeed $t=\gamma/(y^2-y)$, the point above zero is $y=\infty$, and for its uniformizer $\pi=1/y$ the nonidentity automorphism replaces $\pi$ by $\pi/(1+\pi)$. The difference has order two. Thus $\mathrm{Sw}(\xi)=1$, also after inflation to a common Galois cover by the quotient compatibility of upper numbering.

For any representation $A$, the formula for the Swan conductor as the weighted sum of codimensions of higher ramification invariants gives
\[
 \mathrm{Sw}(A\otimes\xi)-\mathrm{Sw}(A)\le
             \dim(A)\mathrm{Sw}(\xi)=\dim A .
\]
For a ramification subgroup on which $\xi$ is trivial the summand is unchanged. For a subgroup on which $\xi$ is nontrivial the difference of codimensions is at most $\dim A$, and its weight occurs in $\mathrm{Sw}(\xi)$. The higher ramification groups are $2$-groups, so averaging gives exact invariants over $\mathbf F_3$. The conductor is consequently additive in short exact sequences.

Let $W=E'_G$ be the maximal trivial quotient and $A=\ker(E'\to W)$. Curve duality identifies $\dim W$ with $h_c^2(V,M')$. The exact sequence for $E'$ and its twist back by $\xi^{-1}$ give
\[
 \mathrm{Sw}(E')=\mathrm{Sw}(A),\qquad
 \mathrm{Sw}(E)=\mathrm{Sw}(A\otimes\xi^{-1})+\dim W .
\]
Applying the preceding inequality to $A\otimes\xi^{-1}$ gives
\[
 2\dim W+\mathrm{Sw}(E')-\mathrm{Sw}(E)\le r .
\]
On $V$, the zeroth groups vanish and Grothendieck--Ogg--Shafarevich gives $\chi_c(V,M)-\chi_c(V,M')=\mathrm{Sw}(E')-\mathrm{Sw}(E)$. Substitution gives $h'_1+h'_2+h_2\le h_1+r$ with all four dimensions taken on $V$.

To pass to $\mathbb G_m$, the zeroth group consists of sections supported at the finitely many points of $Z=\mathbb G_m\setminus V$. Equivalently they are global sections of $\ker(M\to j_*j^*M)$ for $j:V\hookrightarrow\mathbb G_m$. This kernel tensors with the twist, since a lisse rank-one twist trivializes locally and commutes with $j_*$. On finite geometric support its tensor product with the character has the same dimension. Thus $h'_0=h_0$. The open--closed sequence preserves the second group and adds $h_0-\sum_{z\in Z}\dim M_{\bar z}$ to $h_c^1(V,M)$ to obtain $h_1$. The same correction applies to $M'$. This proves the lemma.
\end{proof}

\subsection{The total Betti number}

We now count the cost of adding hyperplanes. Both cutting out a hyperplane and twisting by its reciprocal cost at most the Betti bound in one lower dimension.

\begin{proposition}\label{prop:geo-betti}
For any list of $K$ nonzero affine linear forms as above,
\[
 b_c(U,\mathcal L_g)\le B(D,K),\qquad
 B(D,K)=\sum_{j=0}^D 2^j\binom Kj .
\]
\end{proposition}
\begin{proof}
Delete the last hyperplane and keep track of its missing fibre by excision. To add its character, project the complement by the last linear form and apply Lemma~\ref{lem:geo-twist} in every direct-image degree. Its generic-rank cost is the Betti number of another parallel slice. We describe the spectral-sequence comparison explicitly, as omitting one top-degree term here would alter the bound exponentially after iteration.

Put $L=L_K$ and $g_0=\sum_{j<K}\gamma_j/L_j$ on the deleted complement $U_0$. If $D=0$, the complement is a point; if $K=0$, it is affine space with constant coefficients. The total Betti number is one in both cases. Proceed by induction on dimension and, within each dimension, on $K$. A nonzero constant $L$ changes the phase by a constant. If $L$ is proportional to an earlier form, combine the corresponding fractions and keep just the earlier hyperplane. Both operations reduce the list length by one. We may suppose $L$ is nonconstant and its zero set differs from every earlier hyperplane. In particular no restriction of an earlier form to $L=0$ is identically zero.

The open--closed sequence for $U\subset U_0$ gives
\[
 b_c(U,\mathcal L_{g_0})\le
 b_c(U_0,\mathcal L_{g_0})+
 b_c(U_0\cap\{L=0\},\mathcal L_{g_0}) .
\]
This is at most $B(D,K-1)+B(D-1,K-1)$. It already suffices if $\gamma_K=0$. Otherwise set $t=L$ and let $\pi:U\to\mathbb G_m$ be the resulting projection. For the sheaves $M_j=R^j\pi_!\mathcal L_{g_0}$ of generic rank $r_j$, the projection formula gives $R^j\pi_!\mathcal L_g=M_j\otimes\mathcal L_{\gamma_K/t}$. These sheaves are constructible. Their stalks are the fibre groups and vanish outside $0\le j\le2(D-1)$. We may choose a single $t_1\in \Omega^\times$ in the common dense open of local constancy, avoiding the finitely many parallel sections on which an earlier $L_j$ vanishes identically. Then
\[
 \sum_j r_j=b_c(U_0\cap\{L=t_1\},\mathcal L_{g_0})
            \le B(D-1,K-1) .
\]

Use $a_i=\sum_j h_c^i(\mathbb G_m,M_j)$, with primes for the twisted terms. These are the dimensions in the three columns of the compact-support Leray spectral sequence. The twisted sequence gives $b_c(U,\mathcal L_g)\le a'_0+a'_1+a'_2$. In the untwisted sequence the only possible differential from the second page onward goes from column zero to column two, lowering the row by one. The sum of its ranks is at most $a_2$. Consequently
\[
 b_c(U,\mathcal L_{g_0})\ge a_0+a_1+a_2-2a_2 .
\]
This calculation with the spectral sequence expresses the same inequalities as the successive truncations used in the formal proof. Summing Lemma~\ref{lem:geo-twist} over $j$ gives
\[
 b_c(U,\mathcal L_g)\le a'_0+a'_1+a'_2
 \le a_0+a_1-a_2+\sum_j r_j
 \le b_c(U,\mathcal L_{g_0})+\sum_j r_j .
\]
Inserting the two bounds gives $B(D,K-1)+2B(D-1,K-1)$. Pascal's identity identifies this with $B(D,K)$, completing the induction.
\end{proof}

\subsection{Descent, weights and the finite sum}

We specialize to evaluation of polynomials of degree less than $D$. This gives the required independence of the normals even when the poles of the phase belong to extension fields.

\begin{theorem}\label{thm:geo-sum}
Let $q=2^a$, $a\ge1$, $D\ge1$ and $\Omega=\overline{\mathbf F}_q$. Take a list of triples $(\beta_j,u_j,\gamma_j)\in \Omega^3$, $1\le j\le K$, permuted as a multiset by $q$-power Frobenius. Put
\[
 L_j(x)=u_j+\sum_{i=0}^{D-1}x_i\beta_j^i,\qquad g(x)=\sum_j\gamma_j/L_j(x).
\]
If at least $D-1$ different $\beta$ have some $c$ with $\sum_{\beta_j=\beta,\,u_j=c}\gamma_j\ne0$, then, for $\psi(v)=(-1)^{\operatorname{Tr}_{\mathbf F_q/\mathbf F_2}(v)}$,
\[
 \left|\sum_{\substack{x\in\mathbf F_q^D\\ L_j(x)\ne0\ \forall j}}\psi(g(x))\right|
 \le B(D,K)\,q^{(D+1)/2}.
\]
\end{theorem}
\begin{proof}
For $s\le D$ distinct parameters $\beta$, the determinant in their first $s$ columns is the Vandermonde product $\prod_{b<b'}(\beta_{b'}-\beta_b)$ for any chosen ordering. Thus the distinct labelled clusters satisfy the independence hypothesis. The product $G=\prod_j L_j$ and the numerator $\sum_j\gamma_j\prod_{l\ne j}L_l$ are fixed by Frobenius, so both have coefficients in $\mathbf F_q$. Hence the complement, its phase and the Artin--Schreier cover descend. Values of any chosen representative of $g$ outside $U$ are immaterial.

The Frobenius trace of $\mathcal L_{\mathbf Q_3}(g)$ at a rational point is $\psi(g(x))$ and the sign character is pointwise pure of weight zero. By Theorem~\ref{thm:inputs-trace}, the degree-$i$ contribution to the sum is bounded by $q^{i/2}$ times the rational dimension. The integral coefficient sequence in Section~\ref{sec:inputs} bounds this dimension by $h_c^i(U,\mathcal L_g)$. Proposition~\ref{prop:geo-van} leaves degrees $D,D+1$ only. The triangle inequality and Proposition~\ref{prop:geo-betti} give
\[
 \left|\sum_{x\in U(\mathbf F_q)}\psi(g(x))\right|
 \le h_c^D q^{D/2}+h_c^{D+1}q^{(D+1)/2}
 \le B(D,K)q^{(D+1)/2}. \qedhere
\]
\end{proof}

\subsection{One and two variables}

In one variable, combine all equal geometric poles in the partial fractions of $g$. If $m$ points are excluded and $s$ of them have nonzero residue after combination, the Swan conductor is one at each of the $s$ poles. The function is regular at infinity. Grothendieck--Ogg--Shafarevich gives $\chi_c=1-m-s$. If $s>0$, then $h_c^0=h_c^2=0$ by the curve argument above and $h_c^1=m+s-1$, giving $(m+s-1)\sqrt q$ as an upper bound for the sum. If $s=0$, the phase is zero for the forms in Theorem~\ref{thm:geo-sum}. Then $h_c^0=0$, $h_c^1=m$, $h_c^2=1$ and the sum equals $q$ minus the number of rational excluded points. For $D=1$ the required number of active clusters is zero, so this latter possibility accounts for the power $q$ in the uniform estimate.

In two variables $L_j=x_0+\beta_j x_1+u_j$. If there is one active cluster, take a projection transverse to the finitely many directions. Away from the images of pairwise intersections of nonparallel lines, the fibres are punctured lines with a genuine pole. Their $H_c^2$ vanishes. Thus $R^2p_!$ has finite support, and $H_c^4$ vanishes. Affine vanishing leaves $H_c^2,H_c^3$, of total dimension at most
\[
 B(2,K)=1+2K+4\binom K2=1+2K^2 .
\]
The uniform estimate is $(1+2K^2)q^{3/2}$. For a concrete example take two parallel lines with $\beta_1=\beta_2=0$, $u_1=0,u_2=1$ and both coefficients one. Then
\[
 U=(\mathbb A^1\setminus\{0,1\})\times\mathbb A^1,\qquad
 g=1/x_0+1/(x_0+1).
\]
The one-variable calculation gives $h_c^1=3$ on the first factor, and the second factor contributes one dimension in degree two. K\"unneth gives $h_c^3=3$ on $U$, with all the other groups zero. Indeed over $\mathbf F_4$ the two allowed values of $x_0$ satisfy $x_0(x_0+1)=1$. Both give phase $1$, whose absolute trace is zero, and there are four free choices of $x_1$. The sum is eight. This example illustrates both the occurrence of the extra degree and the slack in the total dimension estimate.

We can also see the exponent $3/2$ in this example by keeping the lines fixed and varying the field. This last calculation concerns the sharpness of the estimate and lies outside the certificate. Let $E$ be the smooth projective model of $y^2-y=1/(x^2+x)$ over $\mathbf F_2$. A simple pole has one point above it with different exponent two: the extension is totally ramified, $1/y$ is a uniformizer, and translation by one changes this uniformizer by an element of valuation two. Away from the two poles the cover is \'etale. Riemann--Hurwitz therefore gives $2g(E)-2=-4+2+2=0$. The two poles each have a rational point above them, and the two points above infinity are rational. These are all four points of $E(\mathbf F_2)$. Thus the two geometric Frobenius eigenvalues on $H^1(E)$ are $\alpha,\bar\alpha$, the roots of $X^2+X+2$, with $\lvert\alpha\rvert=\sqrt2$. Over $\mathbf F_{2^a}$ the sign sum in the $x$ variable equals $\#E(\mathbf F_{2^a})-(2^a+1)-1=-\alpha^a-\bar\alpha^a-1$, where the last subtraction removes the sign $+1$ at infinity. The plane sum is $2^a$ times this quantity. Along a sequence $a\to\infty$ the powers of $\alpha/\sqrt2$ approach $1$ by compactness of the circle (take differences of exponents in a convergent subsequence). The absolute values of the plane sums divided by $(2^a)^{3/2}$ then tend to $2$. Hence the exponent in dimension two is optimal under the stated activity hypothesis.

\section{Averaging the fourth-power fibres}\label{sec:chowla}

We now prove the $k$-point estimate. The geometric bound requires many
distinct directions in which the phase has a pole. A shift can lose such
directions when its derivative has repeated roots, when a numerator
vanishes, or when two shifts have the same polar hyperplane. We count
the losses using three different pieces of the coefficients of $f$.

Write $F=\mathbb F_q$, and number the shifts $h_0,\ldots,h_{k-1}$.
Suppose $n\ge4$ and $\deg h_i<n$. In this section put
\[
 d=\lfloor(n-1)/2\rfloor,\qquad
 D=\lfloor(n+3)/4\rfloor,\qquad
 D_1=\lfloor(n+1)/4\rfloor.
\]
Write $O(g)$ for the polynomial with coefficient of $Y^j$ equal to
the coefficient of $T^{2j+1}$ in $g$. Thus $g'(T)=O(g)(T^2)$.
Every monic $f$ of degree $n$ occurs exactly once in
\[
 \begin{split}
  r&=\mathbf1_{2\mid n}T^n+T B(T^2)+T^2 A(T^4),\\
  f&=r+\Phi(w),\qquad \Phi(w)=w(T^2)^2.
 \end{split}
\]
For $n$ even, $B$ ranges over all polynomials of degree at most $d$.
For $n$ odd it is monic of degree $d$. The variables $A,w$ have
degree less than $D_1,D$ respectively. Indeed the three variables give
the odd coefficients, the free coefficients in degrees $2\bmod4$, and
the free coefficients in degrees $0\bmod4$. In the last group the
coefficient map is squaring, a bijection of $F$.

\subsection{The degree lost to repeated factors}

For $0\ne B_i=B+O(h_i)$ factor $B_i=c_i S_i R_i$, where
$c_i$ is its leading coefficient, $S_i$ is the product of the monic
irreducibles of multiplicity exactly one, and $R_i$ the product of
the remaining prime powers with their full multiplicities. A monic
polynomial all of whose prime factors occur to exponent at least two
is called powerful. Thus $S_i$ and $R_i$ are coprime and $R_i$ is
powerful, with $1$ allowed. Measure the loss by
\[
  b_d(B_i)=d-\deg B_i+\deg R_i=d-\deg S_i,\qquad
  b_d(0)=d+1.
\]
The term $d-\deg B_i$ will also control the coefficients we fix at infinity.

\begin{lemma}\label{lem:power-defect}
For $q\ge4$, $n\ge1$, $k\ge1$, $\deg h_i<n$, and every integer $t\ge0$,
the number of monic $f$ of degree $n$ for which
$\sum_i b_d(O(f+h_i))\ge t$ is at most $10kq^{n-t/(2k)}$.
\end{lemma}
\begin{proof}
A powerful polynomial has a square divisor accounting for most of its
degree. We count such polynomials, then allow a loss in degree in the
odd coefficients of a monic polynomial of even degree.

Each powerful monic polynomial of degree $j$ has the form $U^2V^3$
with $U,V$ monic. For a prime of odd multiplicity remove one cube,
and put the remaining even exponent into the square. For $s=\deg V$
there are at most $q^{(j-3s)/2}q^s$ choices, and only degrees with
$0\le3s\le j$ and $j-3s$ even occur. Summing over $s$ gives at most
$2q^{j/2}$ since $q^{-1/2}\le1/2$. Thus the number of monic polynomials
of degree $e$ whose powerful part has degree at least $u$ is at most
\[
  \sum_{j=u}^e 2q^{j/2}q^{e-j}\le4q^{e-u/2}.
\]

For $B$ of arbitrary leading coefficient and degree $d-g$ there are
at most $q$ choices for its scalar. If $b_d(B)\ge u$ its powerful
part has degree at least $\max(0,u-g)$. The contribution at $g$ is
at most $4q^{d+1-u/2}q^{-g/2}$. Summing over $0\le g\le d$ and
allowing $B=0$ costs at most $10q^{d+1-u/2}$ when $u\le d+1$.
For larger $u$ the set is empty.

For odd $n=2d+1$ there are $q^{d+1}$ choices of even coefficients,
and the odd part is monic of degree $d$. For even $n=2d+2$ there
are $q^{d+1}$ choices of free even coefficients and $B$ has arbitrary
leading coefficient. The preceding bounds give at most $10q^{n-u/2}$
in either case. Translation by $h_i$ permutes the monic polynomials
of degree $n$. At least one of the $k$ losses must be at least
$\lceil t/k\rceil$, so summing over the possible indices proves the lemma.
\end{proof}

\subsection{The inactive poles}

We fix $B$ and use the free coefficients of $A$ to count a second
exceptional set. Write $r_i=r+h_i$, and write $g^{[j]}$ for the
coefficient of $Z^j$ in $g(T+Z)$. At a simple root $\beta$ of
$B_0$, the numerator in the fibre formula is zero exactly when
$r_0^{[2]}(\sqrt\beta)=0$. All roots and their unique square roots
in this argument are taken in an algebraic closure of $F$.

\begin{lemma}\label{lem:inactive-count}
For fixed $B$, a finite set $E$ of $N$ distinct points of the algebraic
closure, and $0\le m\le D_1$, the proportion of $A$ for which
$r_0^{[2]}(\sqrt\beta)=0$ at $m$ or more points $\beta\in E$ is at most
$\binom Nm q^{-m}$.
\end{lemma}
\begin{proof}
The second Hasse derivative of $T^2 A(T^4)$ is $A(T^4)$. Thus the
condition at $\beta$ prescribes $A(\beta^2)$, with the prescribed value
depending only on $B,h_0,n,\beta$. Distinct $\beta$ give distinct squares.
On a fixed $m$-element subset the solutions form an empty set or a
translate of a kernel. Over the algebraic closure the evaluation
matrix has rank $m$, by the Vandermonde determinant on the columns of
degrees $0,\ldots,m-1$. A family of coefficient vectors over $F$ which
is independent over $F$ remains independent after extension of scalars,
by a nonzero minor. The kernel over $F$ therefore has dimension at most
$D_1-m$. Divide its cardinality bound by $q^{D_1}$ and sum over the
$\binom Nm$ subsets.
\end{proof}

Now assume the shifts are distinct, and put
$H=\sum_{i\ne0}\deg(h_i-h_0)$, an empty sum when $k=1$.
For a positive integer $t$ with $2t+H+3<D$, put
\[
 m=D-(2t+H+3).
\]
Call $B$ exceptional if $\sum_i b_d(B_i)\ge t$. Otherwise all $B_i$
are nonzero, since $d+1\ge D$.
For such a $B$ call $A$ exceptional if
$r_0^{[2]}(\sqrt\beta)=0$ at $m$ or more roots of $S_0$.
Here $m\le D_1$ since $D-D_1\le1$.
There are $N=\deg S_0\le d\le2D$ candidate roots. By
Lemma~\ref{lem:inactive-count}, at most a fraction $2^{2D}q^{-m}$
of $A$ are exceptional. Both exceptional sets may be counted with
the trivial bound $|\mu|\le1$ on their summands.

\subsection{The phase for the remaining polynomials}

We cut the $w$-sum into pieces on which all repeated-root
contributions, and the contribution at infinity, are constant.
On each piece we exhibit enough active directions to apply the
geometric bound. Let
\[
 Q=\prod_i R_i,\qquad e=
 \begin{cases} 1+\max_i(d-\deg B_i),& n\text{ even},\\
                0,&n\text{ odd},\end{cases}
 \qquad s=D-\deg Q-e.
\]
For nonexceptional $B$ one has $\deg Q+e\le t$. Indeed, the degree of
$Q$ uses exactly the sum of the powerful-part degrees, while a single
largest degree drop is bounded by the sum of all the drops. For even
$n$ the extra unit is allowed by the strict inequality defining
nonexceptional $B$. In particular $D-t\le s\le D$ and $s\ge1$.

\begin{proposition}\label{prop:good-chowla}
For each nonexceptional pair $B,A$, the sum of the products
$\prod_i\mu(r_i+\Phi(w))$ over $\deg w<D$, divided by $q^D$, has absolute
value at most
\[
 q^{1/2} q^{-s/2}\sum_{j=0}^s 2^j\binom{2kD}{j}.
\]
\end{proposition}
\begin{proof}
We keep the remainder of $w$ modulo $Q$ and the top $e$ quotient
coefficients fixed. The remaining variable has degree less than $s$.
One distinguished shift suffices to produce the active directions,
provided we remove points at which another shift has the same
denominator.

Euclidean division followed by separation of the quotient at degree
$s$ gives uniquely
\[
 w=b+Q(T^s z+v)=w_0+Qv,\qquad
 \deg b<\deg Q,\quad \deg z<e,\quad \deg v<s.
\]
There are $q^{D-s}$ choices of $(b,z)$. For each $i$ the perturbation
$Qv$ has degree less than $D-e$, so the conditions for freezing the
coefficients at infinity in the fourth-power fibre identity hold.
If $r_i+\Phi(w_0)$ meets $R_i(T^2)$, their common root persists under
all these perturbations. It is also a root of $(r_i+\Phi(w))'=B_i(T^2)$,
so the whole piece is zero.

For the other pieces write $u_{i\beta}^2=r_i(\sqrt\beta)$ and let
$\gamma_{i\beta}$ be the residue numerator of the fourth-power identity
at a root $\beta$ of $S_i$. In particular,
\[
 \gamma_{i\beta}^2=
 \frac{r_i^{[2]}(\sqrt\beta)^3}{r_i^{[3]}(\sqrt\beta)^2}.
\]
The denominator here is nonzero, since $r_i^{[3]}(\sqrt\beta)=B_i'(\beta)$.
The separability conditions are $w(\beta)+u_{i\beta}\ne0$ for every
such $(i,\beta)$. A failed condition at $Q(\beta)=0$ annihilates the
whole piece. The remaining fixed terms contribute a constant sign.
For $Q(\beta)\ne0$ the phase becomes a sum of fractions
\[
 \frac{\gamma_{i\beta}/Q(\beta)}
 {v(\beta)+(w_0(\beta)+u_{i\beta})/Q(\beta)}.
\]
All triples of evaluation point, translate and numerator are permuted
by $q$-power Frobenius, since the square roots are unique. The fixed
terms also form a Frobenius-stable sum, so it lies in $F$. Multiplying
the signs of the shifts adds their phases in the trace character.
Coincident denominators require addition of their numerators, even when
the common hyperplane is excluded from the domain.

To count distinct evaluation points still carrying a nonzero
coefficient, start with the $d-b_d(B_0)$ roots of $S_0$. Discard
roots of $Q$, at most $\deg Q<t$. Discard also the points $\beta$
for which $h_i(\sqrt\beta)=h_0(\sqrt\beta)$ for some $i\ne0$.
The injectivity of square roots bounds their number by $H$.
Finally discard the fewer than $m$ roots at which
$r_0^{[2]}(\sqrt\beta)=0$. At every remaining point the fraction
from shift zero has nonzero numerator. Equality of its translate with
that of another shift would give $u_{i\beta}=u_{0\beta}$ and hence,
by squaring, $h_i(\sqrt\beta)=h_0(\sqrt\beta)$. Thus its pole survives
after combining denominators. Using $d\ge2D-2$ and $b_d(B_0)<t$, the
number left is at least
\[
 d-2t-H-m\ge D+1\ge s-1.
\]
The number of indexed denominators is $K\le\sum_i\deg S_i\le kd\le2kD$.
In coordinates the normal at $\beta$ is $(1,\beta,\ldots,\beta^{s-1})$.
The geometric estimate in dimension $s$ therefore bounds each piece by
$q^{(s+1)/2}\sum_{j\le s}2^j\binom Kj$ in absolute value, where $j$
starts at zero. Multiplication by the number $q^{D-s}$ of pieces and
monotonicity in $K$ give the assertion.
\end{proof}

\subsection{The exponent in the error term}

The number of hyperplanes can be nearly $2k$ times the dimension
available before the subdivision. The cost of choosing the
hyperplanes, including the factor of two for their conductors, gives
the field-size condition. For $x>1$ put
\[
 \mathcal E(x)=2\frac{x^x}{(x-1)^{x-1}}.
\]

\begin{lemma}\label{lem:chowla-balance}
If $q>\mathcal E(2k)^2$ and $k\ge1$, there are
$0<\eta<1/4$ and $\delta_0>0$ depending only on $q,k$ such that
whenever $(1-\eta)D\le s\le D$, $s\ge1$ and $m\ge(1-\eta)D$,
\[
 \begin{split}
 q^{-s/2}\sum_{j=0}^s2^j\binom{2kD}{j}
 &\le (s+1)q^{-4\delta_0D},\\
 2^{2D}q^{-m}&\le q^{-4\delta_0D}.
 \end{split}
\]
\end{lemma}
\begin{proof}
Set $L=2kD$. The summands $2^j\binom Lj$ increase up to $s\le L/2$,
since the ratio of consecutive terms is $2(L-j)/(j+1)$.
To bound the last term, set $p=s/L$. In the expansion of
$(p+(1-p))^L$ each term is nonnegative. The term with index $s$
gives
\[
 2^s\binom Ls\le 2^s p^{-s}(1-p)^{-(L-s)}=\mathcal E(L/s)^s .
\]
The logarithmic derivative $\log(x/(x-1))$ of $\mathcal E(x)$ is positive.
Hence $\mathcal E(L/s)\le \mathcal E(2k/(1-\eta))$. At $\eta=0$ we have
$\mathcal E(2k)/\sqrt q<1$ and $4/q<1$ since $\mathcal E(2k)\ge \mathcal E(2)=8$.
By continuity we can choose $0<\eta<1/4$ and then $\delta_0>0$
sufficiently small that
\[
 \left(\frac{\mathcal E(2k/(1-\eta))}{\sqrt q}\right)^{1-\eta}
 \le q^{-4\delta_0},\qquad 4q^{-(1-\eta)}\le q^{-4\delta_0}.
\]
Raising these bounds to the power $D$ gives both inequalities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chowla}]
We reserve a small part of the dimension to handle exceptional
polynomials. Its proportion is chosen before the shifts. The degrees
of differences of shifts can then be absorbed by increasing the
starting degree for the estimate.

The condition on $q$ is precisely
\[
 q>\mathcal E(2k)^2=4\frac{(2k)^{4k}}{(2k-1)^{4k-2}} .
\]
Choose $\eta,\delta_0$ from Lemma~\ref{lem:chowla-balance} and put
$t=\lfloor\eta D/4\rfloor$. For all sufficiently large $n$ (depending
on $H$) we have $1\le t$ and $2t+H+3\le\eta D$. Thus both $m$ and $s$
are at least $(1-\eta)D$. Normalize the sum by $q^n$. The absolute
values of its contributions from exceptional $B$, exceptional $A$ at
the remaining $B$, and all remaining $B,A$, respectively, are at most
\[
 10kq^{-t/(2k)},\qquad q^{-4\delta_0D},\qquad
 q^{1/2}(D+1)q^{-4\delta_0D}.
\]
Indeed $A,w$ range independently for fixed $B$. The middle bound is
the exceptional proportion, and the last is the geometric bound
divided by the cardinality of each $w$-fibre.

Increase the lower cutoff on $n$ to ensure
$t\ge\eta D/8$. Then $D\ge n/4$ shows
$t/(2k)\ge \eta n/(64k)$. Also $(D+1)q^{-2\delta_0D}$ is bounded,
and $2\delta_0D\ge\delta_0 n/2$. Taking
\[
 \delta=\min\{\eta/(64k),\delta_0/2\}
\]
bounds the original sum by a constant times $q^{(1-\delta)n}$.
At the finitely many remaining admissible $n$, the elementary bound
$q^n$ suffices after increasing the constant. This yields a single
$\delta$ for all choices of the shifts and allows the multiplicative
constant to depend on them.
\end{proof}

The combinatorial estimate has the correct exponential rate in the
extreme parameters $s=D$, $L=2kD$. Indeed the index $D$ is a mode of
the binomial distribution with parameters $L,p=D/L$, as is seen from
the ratios of its successive terms. Its probability is at least
$1/(L+1)$. Thus the last term alone lies between
$\mathcal E(2k)^D/(2kD+1)$ and $\mathcal E(2k)^D$. This explains the threshold for the
particular uniform majorant. Counting the exceptional sets by unions,
using $K\le2kD$, and bounding absolute values before summing over
cosets can all lose information about a given family of shifts.

\begin{remark}[A single shift]\label{rem:one-shift}
For $k=1$ the threshold is $64$, so the field-size hypothesis starts
at $q=128$. In fact we can evaluate the sum for every finite field.
Translation by $h_0$ preserves the degree and leading coefficient
when $\deg h_0<n$. Write $M_j=\sum_{f\in\mathcal M_j}\mu(f)$.
Summing $\sum_{a\mid f,\,a\ {\rm monic}}\mu(a)=\mathbf1_{f=1}$
over monic polynomials $f$ of degree $n$ gives
\[
 \sum_{j=0}^n M_j q^{n-j}=\mathbf1_{n=0}.
\]
The divisor identity follows by choosing subsets of the distinct prime
divisors of $f$. Subtracting $q$ times the same identity for $n-1$
gives $M_1=-q$ and $M_n=0$ for $n\ge2$, while $M_0=1$.
Thus the exact answer for one shift already exhibits cancellation in
degree two. The general fibre estimate retains this case with the same
field-size rule as the higher correlations.
\end{remark}

\section{From M\"obius sums to twin primes}\label{sec:twins}

The two-point Chowla theorem applies to fixed translates. Divisors of the two polynomials in a prime pair vary with the degree. We split each von Mangoldt weight at a divisor-degree cutoff. The terms below the diagonal in the two divisor degrees can then be counted in residue classes. Above the diagonal, passing to the complementary divisors leaves a character sum. Close to the diagonal it is enough to vary one factor. Farther away we vary the two factors together, after discarding a set where their pole polynomials have large repeated factors.

\subsection{The Euler product and the small divisors}

Let $F$ have $q$ elements, let $h\ne0$, and write $|d|=q^{\deg d}$ for $d\ne0$. All divisor sums use monic divisors. At a prime $P$, divisibility of either $f$ or $f+h$ eliminates one residue class when $P\mid h$, and two otherwise. Division by the two independent densities gives the local factor
\[
 S_P=\begin{cases}|P|/(|P|-1)&P\mid h,\\1-(|P|-1)^{-2}&P\nmid h.\end{cases}
\]
The primes dividing $h$ form a finite set. For the others, the sum of the deviations from one converges, since there are at most $q^j$ primes of degree $j$ and $(q^j-1)^{-2}\le4q^{-2j}$. This proves convergence of the product over finite subsets. A zero factor makes the product zero. When $q\ge3$, all factors are positive and the sum of their logarithms converges, giving $\mathfrak S_q(h)>0$. This proves both assertions concerning the product, including convergence over fields of arbitrary characteristic.

Fix $n>\deg h$, $n\ge1$, and set $L=\lfloor9n/20\rfloor$. Give monic polynomials the convolution product $(u*v)(f)=\sum_{d\mid f}u(d)v(f/d)$. Counting prime powers among the divisors gives $1*\Lambda=\deg$, and hence $\Lambda=\mu*\deg$. Split the latter identity into $U(f)+V(f)$ according as $\deg d\le L$ or $\deg d>L$. Denote the sum of $g(f)j(f+h)$ over monic $f$ of degree $n$ by $[g,j]$. Then
\[
 [\Lambda,\Lambda]=[U,\Lambda]+[\Lambda,U]-[U,U]+[V,V].
\]
Split $[V,V]=T_{\le}+T_{>}$ according as the two M\"obius divisors $a\mid f, c\mid f+h$ have $\deg a+\deg c\le n$ or $>n$.

\begin{proposition}\label{prop:twin-vaughan}
For $q=2^a\ge4$ one has
\[
 [\Lambda,\Lambda]-\mathfrak S_q(h)q^n=T_{>}+O_{q,h}(q^{(1-1/25)n}).
\]
\end{proposition}
\begin{proof}
The two mixed sums count primes in progressions of small modulus. For the other sums, the Chinese remainder theorem gives the count exactly below the diagonal $\deg a+\deg c=n$. Taking one cumulative sum in each divisor degree exposes an absolutely convergent Euler product.

Write $\phi(a)=|(F[T]/a)^\times|$. For squarefree $a$ coprime to $h$, character orthogonality (Proposition~\ref{prop:inputs-ap}) gives
\[
 \sum_{g\in\mathcal M_n,\ g\equiv h\bmod a}\Lambda(g)
 =q^n/\phi(a)+O(\deg(a)q^{n/2}).
\]
Indeed the principal character gives $q^n$ with at most $\deg a$ removed before division by $\phi(a)$. For a nonprincipal character, the logarithmic derivative of its Dirichlet polynomial expresses the sum as the negative sum of $n$th powers of at most $\deg a-1$ reciprocal roots of absolute value at most $\sqrt q$ (the function-field Riemann hypothesis). For $a=1$ use $\sum_{g\in\mathcal M_n}\Lambda(g)=q^n$, from the logarithmic derivative of $(1-qu)^{-1}$. If $a$ shares a prime with $h$, every contributing $g$ must be a power of that prime, giving a total at most $\deg a$. Thus both mixed terms equal
\[
 M=q^n\sum_{i\le L}(n-i)\sum_{a\in\mathcal M_i,(a,h)=1}\frac{\mu(a)}{\phi(a)}
\]
with errors $O((n+1)^3q^{n/2+L})$. The second mixed term uses $-h$.
For $\deg a+\deg c\le n$, the two congruences are compatible exactly when $(a,c)\mid h$. In that case monic lifts in the fixed residue class modulo $[a,c]$, the monic lcm, number $q^n/|[a,c]|$. In particular this applies throughout $[U,U]$ since $2L\le n$.

We compute the common main term by partial summation in the divisor degrees. Let $C(u)$ generate the degree sums in $M/q^n$ before the weight $(n-i)$, and let $E(u,v)$ generate the bidegree sums of $\mu(a)\mu(c){\bf1}_{(a,c)\mid h}/|[a,c]|$. Put
\[
 G_1(u)=C(u)/(1-u),\qquad G_2(u,v)=E(u,v)/((1-u)(1-v)).
\]
Their values at one are both $\prod_P S_P$. To check this with convergence, write $N_P=|P|$, $e=\deg P$, $U_P=u^e$, $V_P=v^e$. The identity $\prod_P(1-u^e/N_P)^{-1}=(1-u)^{-1}$ follows by summing over monic polynomials. Consequently the local factors are
\[
 \frac{1-{\bf1}_{P\nmid h}U_P/(N_P-1)}{1-U_P/N_P},
 \qquad
 \frac{1-U_P/N_P-V_P/N_P+{\bf1}_{P\mid h}U_P V_P/N_P}{(1-U_P/N_P)(1-V_P/N_P)}.
\]
For any $1<r<q$, their nonconstant coefficients are absolutely summable after weighting by $r^i$ in the first degree alone or, for $G_2$, in the second alone. Indeed away from $h$ the difference from one in the second quotient is $-U_P V_P/((N_P-U_P)(N_P-V_P))$, majorized at $(r,1)$ by $r^e/((N_P-r^e)(N_P-1))$. The same majorant works for $G_1(r)-1$ locally. Summation over $P$ converges by geometric comparison with $\sum_{e\ge1}(r/q)^e$. For $P\mid h$ there are only finitely many geometric series.

Write $g_i=[u^i]G_1$, $g_{ij}=[u^iv^j]G_2$, extending coefficients by zero at negative indices. The coefficients of $C,E$ are respectively the first difference of $g_i$ and the mixed first difference of $g_{ij}$. In a weighted sum up to $L$, summation by parts assigns weight one to $g_i$ for $i<L$ and $n-L$ to $g_L$. In two dimensions the weights multiply. Replacing either set of resulting weights by one over all degrees costs $O_{q,h}((n+1)^2 r^{-L})$, by the absolute tail bound in either coordinate. Thus $M,[U,U]$ each equal $q^n\mathfrak S_q(h)$ up to that relative-to-$q^n$ error. The CRT sum for $T_{\le}/q^n$ uses the same mixed difference with $i,j>L$, $i+j\le n$ and weight $(n-i)(n-j)$. Its absolute value is bounded by $4n^2\sum_{i\ge L,j\ge0}|g_{ij}|$. Take $r=\sqrt q$. The largest remaining exponential rate is $n/2+L\le19n/20$, so that polynomial factors fit within the stated bound.
\end{proof}

\subsection{Two ranges of complementary divisor degrees}

For the rest of this section take $q=2^a\ge2^{19}$. We estimate the part above the diagonal. Write $f=ab$, $f+h=cd$, and let $i=\deg b$, $j=\deg d$. Then $T_{>}$ is the sum of $ij\,R(i,j)$ over $i,j<n-L$, $i+j<n$, where
\[
 R(i,j)=\sum_{\substack{ab+h=cd\\(\deg a,\deg b,\deg c,\deg d)=(n-i,i,n-j,j)}}\mu(a)\mu(c).
\]
All four variables are monic. In characteristic two interchange of the two factorizations gives $R(i,j)=R(j,i)$. Put $s=969/1000$, and write $\mathcal E(\rho)=2\rho^\rho/(\rho-1)^{\rho-1}$ for $\rho>1$. We use that for $K/D\le \rho$, $\rho\ge2$,
\[
 \sum_{\lambda=0}^D 2^\lambda\binom K\lambda\le (D+1)\mathcal E(\rho)^D.
\]
Indeed for $K\le \rho D$ each term is at most $2^D(1+t)^K/t^D$ for $0<t\le1$, by the binomial theorem. Set $t=1/(\rho-1)$.

The distance from the diagonal determines how we use the character-sum estimate. If $i+j>sn$, we fix $a$ and vary $c$. The congruence on $d$ introduces at most $q^{n-i-j}$ Fourier frequencies, and we obtain cancellation at each frequency. If $i+j\le sn$, factoring out $(b,d)$ leaves a common variable $u$ of degree at least $(1-s)n$. We use its coefficients to vary the two signs simultaneously. Table~\ref{tab:twin-parameters} collects the parameters used in these ranges.

\begin{table}[tbp]
\caption{Parameters for the two divisor ranges. The entries from $m$ onward concern the range $i+j\le sn$.}\label{tab:twin-parameters}
\centering\small
\begin{tabularx}{\linewidth}{@{}l X@{}}
\toprule
Parameter & Meaning\\
\midrule
$n$, $L=\lfloor 9n/20\rfloor$ & Degree of $f$ and $f+h$, and cutoff for the M\"obius divisors $a,c$.\\
$i=\deg b$, $j=\deg d$ & Degrees of the complementary divisors in $f=ab$, $f+h=cd$.\\
$s=969/1000$ & Boundary $i+j=sn$ between the two estimates for $R(i,j)$.\\
$B$, $r_0$, $\sigma$ & Odd-coefficient polynomial, fixed polynomial representative on a fourth-power fibre, and number of simple roots of $B$.\\
$D$, $D'$, $J$, $K$ & On a fourth-power fibre, the initial and surviving dimensions, the number of free coefficients in degrees $2\bmod4$, and the number of hyperplanes.\\
$\rho$, $\mathcal E(\rho)$ & Upper bound for the ratio of hyperplanes to free coefficients, and the resulting exponential factor in the character-sum estimate.\\
$m=n-i-j$, $m_0=m/n$ & Degree of the common variable $u$ and its proportion of $n$.\\
$Q_1=W(d,a)$, $Q_2=W(b,c)$ & Square roots of the derivatives $(da)'$ and $(bc)'$. Their powerful parts control how many pole directions are lost.\\
$R_s$, $T_0$, $R_d$ & The exceptional-set cutoff $\lfloor m/40000\rfloor$, the threshold $\lceil m/2000\rceil$ for the powerful part of $Q_1$, and the auxiliary cutoff $\lfloor T_0/4\rfloor$ for that of $d$.\\
$\ell_0=\lceil.003n\rceil$ & Prime-degree cutoff. The five bounds treat primes of degree $\ell>\ell_0$ with square dividing $Q_1$.\\
$v=(j-i)/n$, $x=\ell/n$ & Degree imbalance (after choosing $i\le j$) and relative degree of a prime $P$ with $P^2\mid Q_1$.\\
$k_1=(1+v)/2$, $k_2=(1-v)/2$ & Upper bounds for $\deg Q_1/n$ and $\deg Q_2/n$. In Bound 5 the free dimension is $\lceil n\theta\rceil$, with $\theta=k_1-2x-.001$.\\
\bottomrule
\end{tabularx}
\end{table}

\subsubsection*{One varying sign near the diagonal ($sn<i+j<n$)}
Choose the order $j\le i$. Remove the common divisor $g=(a,c)$, a divisor of $h$, and write $a=ga'$, $c=gc'$, $h=gh'$. Only squarefree $g,a'$ with $(a',g)=1$ contribute. The unrestricted $c'$-sum now carries the restrictions $(c',a'g)=1$ and the condition $d\equiv h'/c'\pmod {a'}$. If $A=\deg a'\le j$, there are $q^{j-A}$ monic lifts. Otherwise the normalized Fourier expansion of the indicator of this affine subspace is an average of characters, indexed by $r$ with $\deg r<A-j$. Explicitly the phase is
\[
 \psi\!\left(\operatorname{res}_{a'}(rh'/c')\right)
 \psi\!\left(\operatorname{res}_{a'}(rT^j)\right).
\]
Here $\operatorname{res}_{a'}(v)$ is the top coefficient of the remainder of $v$ modulo $a'$, in degree $A-1$. The pairing $\operatorname{res}_{a'}(uv)$ is nondegenerate, since multiplying a nonzero remainder of degree $k$ by $T^{A-1-k}$ reads its leading coefficient. Its annihilator of the degree-$<j$ space consists of the polynomials of degree $<A-j$. Partial fractions express this residue as $\sum_{a'(\alpha)=0}v(\alpha)/(a')'(\alpha)$. The factor involving $T^j$ is constant in $c'$.

Write $N=n-j-\deg g$, $D=\lceil N/4\rceil$, $J=\lfloor(N+1)/4\rfloor$. The fourth-power fibre for $c'$ has free variable of length $D$, the coefficients in degrees $2\bmod4$ of length $J$, and $N-D-J$ free coefficients in odd degrees. Let $B(T)$ collect the coefficients in odd degrees. For $B\ne0$, we freeze the powerful part of $B$ and the leading coefficients necessary at infinity. The dimension lost is
\[
 t=\deg\operatorname{pow}(B)+
 \begin{cases}N/2-\deg B& N\ \mathrm{even},\\0& N\ \mathrm{odd}.\end{cases}
\]
Here $\operatorname{pow}(B)$ retains every prime power of exponent at least two with its full multiplicity. In odd degree $B$ is monic of degree $(N-1)/2$. In even degree collect the leading-coefficient choices separately. For either parity the count with prescribed $t$ is $\ll_q q^{N-D-J-t/2}$. Indeed degree loss $e$ costs $q^{-e}$ and a prescribed powerful degree $t-e$ costs $O(q^{-(t-e)/2})$ by the square-times-cube count. The geometric sum over $e$ is bounded. When $B=0$ and $N>0$, the moving polynomial has zero derivative and is a square, so its M\"obius value is zero.

On a coset of free dimension $D'=D-t>0$, the simple roots of $B$ and the roots of $a'g$ give at most $K\le (N-1)/2+A+\deg g$ hyperplanes. The roots of $g$ impose coprimality and carry zero residue. Write $c'=r_0+\Phi(w)$ with fixed polynomial representative $r_0$. Set $Q=\operatorname{pow}(B)$. To compare the two nonconstant phases, take a root $\alpha$ of $a'$ and put $\beta=\alpha^2$. Then
\[
 c'(\alpha)=r_0(\alpha)+w(\beta)^2
           =\big(w(\beta)+\sqrt{r_0(\alpha)}\big)^2.
\]
Consequently the contribution of $\alpha$ to $\operatorname{res}_{a'}(rh'/c')$ is the square of a simple fraction with this linear denominator and numerator $\sqrt{r(\alpha)h'(\alpha)/(a')'(\alpha)}$. The sum of these fractions descends to $F$, since Frobenius permutes them. Squaring the sum preserves its absolute trace. After $w=w_0+Qv$, a root with $Q(\beta)=0$ either makes the whole coset inadmissible or contributes a constant.

At a simple root $\beta$ of $B$, put $\alpha=\sqrt\beta$. The second Hasse derivative $r_{0,2}(\alpha)$ equals $\kappa_\beta+a_1(\beta^2)$, where $a_1$ collects the coefficients in degrees $2\bmod4$ and $\kappa_\beta$ is independent of them. By Proposition~\ref{prop:four-fibre} the square of the sign-phase numerator in the original $w$ coordinate is $r_{0,2}(\alpha)^3/r_{0,3}(\alpha)^2$. Here $r_{0,3}(\alpha)=B'(\beta)\ne0$. If $a'(\alpha)=0$, both phases have denominator $w(\beta)+\sqrt{r_0(\alpha)}$. Their numerators are divided by the same nonzero $Q(\beta)$ on the frozen coset. Cancellation therefore requires
\[
 \big(\kappa_\beta+a_1(\beta^2)\big)^3
 = r_{0,3}(\alpha)^2\,r(\alpha)h'(\alpha)/(a')'(\alpha).
\]
If $a'(\alpha)\ne0$, only the sign phase contributes and the right side is replaced by zero. In each case there are at most three forbidden values at the evaluation point.

Write $\sigma$ for the number of simple roots of $B$. If $D'\ge2$, their count satisfies $\sigma\ge J+D'-2$, directly from $\sigma=\deg B-\deg\operatorname{pow}(B)$ and the four residues of $N$ modulo four. Failure of $D'-1$ active points requires at least $J$ forbidden values. Interpolation gives at most $3^J\binom{\sigma}{J}\le2\cdot12^J$ bad $a_1$, since $\sigma\le2J+1$. For $D'=1$ every $a_1$ satisfies the required activity. Each good coset has absolute sum bounded by
\[
 q^{(D'+1)/2}\sum_{\lambda=0}^{D'}2^\lambda\binom K\lambda .
\]
Freezing multiplies the number of cosets by $q^t$. Its net cost $q^{t/2}$ cancels the saving $q^{-t/2}$ in the number of $B$. Use the binomial bound at the original dimension $D$, since $D'\le D$. If $t\ge D$, the trivial bound already saves $q^{-D/2}$ after summing $B$. We obtain, uniformly in the Fourier index,
\[
 O_q\big((D+1)^2\mathcal E(6.01)^D q^{N-D/2}+12^J q^{N-J}\big).
\]
Indeed $K/D\le 2+4(n-i)/(n-j)+O_h(1/n)\le6.01$ for sufficiently large $n$. This argument explains why simply discarding fibres with a large powerful part gives a weaker estimate here.

After summing $a'$ and Fourier averaging, the additional factor is $q^A\max(1,q^{j-A})\le q^{n-i}$, because $i+j<n$. There are at most $2^{\deg h}$ choices of $g$. To compare the principal term with $q^n$, compute the available exponent per free coefficient
\[
 E=\tfrac12-4(1-(i+j)/n)/(1-j/n)
 \ge\tfrac12-4(1-s)/(1-s/2)=535/2062.
\]
For fixed $i+j$ the worst case is $i=j$. Replacing $n-j$ by $N$ and rounding $D$ changes this lower bound by $O_h(1/n)$. Now $\mathcal E(6)=2\cdot6^6/5^5$, $(\log\mathcal E)'(\rho)=\log(\rho/(\rho-1))$, so $\mathcal E(6.01)<30$. The inequalities $30^{11}<2^{54}$ and $54/209<535/2062-1/1000$ show that the rounded rate saves at least $q^{-D/2000}$. Here $D\ge n/10$ eventually. The inactive term has rate $12^Jq^{-J}$ in place of $\mathcal E(6.01)^Dq^{-D/2}$, which is smaller up to a constant since $J=D+O(1)$. This gives $R(i,j)\ll_{q,h}(n+1)^2 q^{(1-1/20000)n}$ in the upper range.

\subsubsection*{A common variable away from the diagonal ($i+j\le sn$)}
Choose $i\le j$. Removing $(b,d)=g\mid h$ replaces $(b,d,h,n,i,j)$ by $(b/g,d/g,h/g,n-\deg g,i-\deg g,j-\deg g)$. Both degree inequalities $j\le .55n$ and $i+j\le sn$ persist. We now suppose $(b,d)=1$. Choose $a_0$ of degree $<j$ with $a_0 b\equiv h\bmod d$, and put $c_0=(a_0 b+h)/d$. With $m=n-i-j$ the full parametrization is
\[
 a=a_0+du,\qquad c=c_0+bu,\qquad u\in\mathcal M_m.
\]
Indeed division of $a$ by $d$ gives exactly this quotient. There are at most $q^n$ quadruples for the prescribed degrees. We must save a positive fraction of an exponent of order $n$, although the variable $u$ may have degree only $.031n$.

Put $W(M,f)=\sqrt{(Mf)'}$, a polynomial since every exponent in the derivative is even and $F$ is perfect, and write $Q_1=W(d,a)$, $Q_2=W(b,c)$. The identities
\[
 bQ_1+dQ_2=\sqrt{(bdh)'},\qquad
 W(M,f+Mv)=W(M,f)+M\sqrt{v'}
\]
follow by squaring. Thus both $Q_1,Q_2$ depend on $u$ only through its odd coefficients. We give the count that permits both to be used as pole polynomials.

\begin{lemma}\label{lem:twin-measure}
Assume $q\ge2^{19}$. Set $R_s=\lfloor m/40000\rfloor$ and let $B(T)$ collect the coefficients of $u$ in degrees $2k+1$. Up to $O_{q,h}((n+1)^5q^{(1-1/20000000)n})$ quadruples, all the following hold.
\[
\begin{gathered}
\deg\operatorname{pow}(d)<R_s,\quad
\deg\operatorname{pow}(b)<\lfloor R_s/4\rfloor,\quad
 B\ne0,\quad \deg B\ge\lfloor m/2\rfloor-R_s,\\
 \deg\operatorname{pow}(Q_1)<m/2000,\qquad
 \deg\operatorname{pow}(Q_2)<R_s .
\end{gathered}
\]
For the zero polynomial we set $\operatorname{pow}(0)=1$ in these inequalities.
\end{lemma}
\begin{proof}
The free coefficients of $b,d,u$ control three exceptions directly. Uniform distribution of the Wronskian for one varying polynomial controls $Q_2$. For $Q_1$ we need several counts of the same prime-square divisibility event because the dimension in which it gives independent linear conditions changes with the prime degree.

A powerful part of degree $\ge r$ in a uniform monic polynomial costs $O_q(q^{-r/2})$ by the square-times-cube count. This applies to both $b$ and $d$ because the number of $u$ per pair is $q^m$. If $m$ is odd, $B$ is monic of degree $(m-1)/2$. In even degree its top $R_s$ coefficients are unrestricted, so their simultaneous vanishing costs $q^{-R_s}$ and includes $B=0$ when $n$ is large.

For squarefree monic $M$ of degree $t$ and $f$ varying through $\mathcal M_N$, $N\ge t$, the values of $W(M,f)$ are uniform on $\mathcal M_{K_W}$ for $N-t$ odd and on the polynomials of degree $<K_W$ for $N-t$ even, where $K_W=\lfloor(N+t)/2\rfloor$. To see this, differences $v$ have degree $<N$. The kernel is characterized by $Mv$ a square, or $v=Mw^2$, and thus has size $q^{\lceil(N-t)/2\rceil}$. The image of the difference map lies in the degree-$<K_W$ space and its size is $q^{K_W}$. The leading term of $(MT^N)'$ gives the asserted translate. Consequently divisibility by a modulus of degree $e$ costs at most $q^{-\min(e,K_W)}$ on a nonempty congruence class. Write $b=u_b^2 b_{\rm sf}$ with $b_{\rm sf}$ squarefree. Then $Q_2=u_b W(b_{\rm sf},c)$, and the degree of the powerful part can increase by at most $2\deg u_b$ on multiplication by $u_b$, by comparing prime valuations. Good $b$ have $2\deg u_b<R_s/4$, so a powerful degree at least $R_s$ forces one of degree $>3R_s/4$ in the latter Wronskian. For fixed $b,c$, $d$ is determined modulo $b/(b,c)$ and $(b,c)\mid h$. There are at most $q^{j-i+\deg h}$ possibilities for $d$. Uniformity in $c$ and the powerful count give $O_{q,h}(q^{n-3R_s/8})$ exceptions. Uniformity in the degree-$<K_W$ space follows by summing over degree and leading coefficient.

\smallskip\noindent\emph{Small prime squares in $Q_1$.} Put $T_0=\lceil m/2000\rceil$, $R_d=\lfloor T_0/4\rfloor$ and $\ell_0=\lceil .003n\rceil$. Discarding $\deg\operatorname{pow}(d)\ge R_d$ costs $O(q^{n-R_d/2})$. Any powerful polynomial with all prime factors of degree $\le\ell_0$ and degree $\ge T_0$ has a powerful divisor of degree $r$ between $T_0$ and $T_0+3\ell_0$. To find one, break each exponent into blocks of two and three and accumulate blocks until the target is reached. This interval is contained in $[T_0,\lfloor m/2\rfloor]$ for large $n$ since $m\ge.031n$. For fixed $b,d$ and fixed divisor $U$, requiring $U\mid Q_1$ restricts $\sqrt{u'}$ modulo $U/(U,d)$. At a prime common to $U$ and $d$ of multiplicity one in $d$, $P\mid Q_1$ implies $P\mid a$ by $Q_1^2=d'a+da'$, so $P\mid h$. Hence $\deg(U,d)\le\deg h+\deg\operatorname{pow}(d)$ on contributing tuples. There are $O(q^{r/2})$ possible powerful moduli of degree $r$. Summation over $r$ bounds these tuples by $O_{q,h}(q^{n+R_d-T_0/2})$.

\smallskip\noindent\emph{Large prime squares in $Q_1$.} It remains to treat primes $P$ of degree $\ell>\ell_0$ whose square divides $Q_1\ne0$. Such $P$ do not divide $h$ for sufficiently large $n$. A prime $P\mid d$ with this property must divide $\operatorname{pow}(d)$, violating the cutoff since $\ell>R_d$. For $P\mid b$ we gain $q^{-\ell}$ among $b$ and, by the preceding congruence in $\sqrt{u'}$, a further $q^{-\min(2\ell,\lfloor m/2\rfloor)}$. There are at most $q^\ell$ choices of $P$. Now take $P\nmid bd$. Put
\[
 v=(j-i)/n,\quad x=\ell/n,\quad m_0=m/n,\quad
 k_1=(1+v)/2,\quad k_2=(1-v)/2,\quad \theta=k_1-2x-.001 .
\]
We now count the same event in five ways. The first three counts impose a divisibility condition on the coefficients left free by fixing two factors. When these counts save too little, we use either a semilinear equation or cancellation in a Fourier sum. Figure~\ref{fig:bound-coverage} illustrates the choice at a fixed $m_0$.

Write $e_1,\ldots,e_5$ for the normalized exponents below. An exponent $e_t$ means that the count at degree $\ell$ is at most $q^{n(1+e_t)}$, up to factors polynomial in $n$ and constants depending on $q,h$. We use $e_5$ only when $\theta>0$ and the dimension satisfies the conditions of Bound~5 below.
\[
\begin{aligned}
 e_1 &=\max(-x,x-m_0/2),\\
 e_2 &=\max(x-v,-x,x-k_2),\\
 e_3 &=v-x,\\
 e_4 &=\max(k_2-2x,-x)+\frac{\min(x,k_2)+(j/n-1/2)_+}{\log_2 q},\\
 e_5 &=\max\!\left\{-x,\ \theta-i/n-x,\
 v-x-\theta\left(\tfrac12-\log_q\mathcal E\big(\max(2,j/(n\theta))\big)\right)\right\}.
\end{aligned}
\]
Here $y_+=\max(y,0)$. In $e_5$ we allow an additional $R_d/(2n)+O(1/n)$ in the first two terms for the square factor of $d$ and integer rounding. Bound 1 is effective for small $x$, Bound 2 when $x$ lies sufficiently below $v$, and Bound 3 when it lies sufficiently above $v$. Bounds 4 and 5 handle large imbalance and the narrow interval around $x=v$, respectively. We derive the estimates and then check the numerical margins at their boundaries.

\begin{figure}[htbp]
\centering
\begingroup
\setlength{\unitlength}{1bp}
\newcommand{\regionlabel}[3]{\put(#1,#2){\makebox(0,0){\small Bound~#3}}}
\begin{picture}(419,227)(-36,-24)
\put(0,0){\pdfliteral {
  q .94 0 0 .55 0 0 cm
  .86 .93 .97 rg 0 3 m 280 3 l 280 147 l 0 147 l h f
  .85 .93 .86 rg 150 147 m 280 147 l 280 277 l h f
  280 3 m 400 3 l 400 210 l 280 210 l h f
  .94 .90 .82 rg 0 147 m 144 147 l 280 283 l 280 320 l 0 250 l h f
  .88 .87 .94 rg 280 210 m 400 210 l 400 350 l 280 320 l h f
  .61 .38 .20 rg 144 147 m 150 147 l 280 277 l 280 283 l h f
  .27 G .85 w
  0 147 m 280 147 l S
  144 147 m 280 283 l S 150 147 m 280 277 l S
  280 3 m 280 320 l S 280 210 m 400 210 l S
  0 3 m 400 3 l 400 350 l 0 250 l h S
  0 3 m 0 350 l S
  280 3 m 280 -3 l S 400 3 m 400 -3 l S
  0 3 m -4 3 l S 0 147 m -4 147 l S
  0 210 m -4 210 l S 0 350 m -4 350 l S
  157 220 m 171 220 l 197 197 l S
  Q}}
\put(-6,1.65){\makebox(0,0)[r]{\footnotesize $.003$}}
\put(-6,80.85){\makebox(0,0)[r]{\footnotesize $.147$}}
\put(-6,115.5){\makebox(0,0)[r]{\footnotesize $.21$}}
\put(-6,192.5){\makebox(0,0)[r]{\footnotesize $.35$}}
\put(0,-7){\makebox(0,0){\footnotesize $0$}}
\put(263.2,-7){\makebox(0,0){\footnotesize $.28$}}
\put(376,-7){\makebox(0,0){\footnotesize $.40$}}
\put(188,-19){\makebox(0,0){\small $v=(j-i)/n$}}
\put(-5,202){\makebox(0,0)[l]{\small $x=\ell/n$}}
\put(106,165){\makebox(0,0){\footnotesize $x=(1+v)/4$}}
\regionlabel{130}{42}{1}
\regionlabel{228}{95}{2}
\regionlabel{320}{53}{2}
\regionlabel{47}{110}{3}
\regionlabel{320}{148}{4}
\put(145,121){\makebox(0,0)[r]{\small Bound~5}}
\end{picture}
\endgroup
\caption{Choice of bound at $m_0=.30$. The sloping upper edge follows from
$2\ell\le\deg Q_1\le(n-i+j)/2$. For $v<.28$, the horizontal division
is at $x=m_0/2-.003$. Above it Bound~5 occupies the strip $|x-v|<.003$.
For $v\ge.28$ the division is at $x=.21$ for every $m_0$.
The right edge is $v=\min(1-m_0,.10+m_0)$ since $i\ge0$ and $j\le.55n$.}
\label{fig:bound-coverage}
\end{figure}

\smallskip\noindent\emph{Bound 1 (the congruence in the common variable $u$).} For fixed $b,d$ the congruence with $U=P^2$ costs $q^{-\min(2\ell,\lfloor m/2\rfloor)}$, since $P\nmid d$. Summing over at most $q^\ell$ primes gives $e_1$ after normalization.

\smallskip\noindent\emph{Bound 2 (differences of $d$ for fixed $b,c$).} Fix $P,b,c$ and take differences from a particular solution $d_0$. Put $g=(b,c)$, which divides $h$. Every difference is $(b/g)w$ with $\deg w<j-i+\deg g$. Subtracting the cross identity gives $wQ_2\equiv\sqrt{(ghw)'}\pmod {P^2}$. The initial solution costs at most $q^{n+i-j+\ell}$. In the differences write $b=u_b^2 b_{\rm sf}$ as above with $\deg u_b=e$. For $t=\min(2,\operatorname{ord}_P w)$, $w\ne0$, there are at most $q^{j-i+\deg g-t\ell}$ choices (none if the exponent is nonpositive). The congruence costs at least $\min((2-t)\ell,\lfloor nk_2\rfloor-e)$ coefficients of $c$, as $P\nmid u_b$. The sum of the two losses is at least $\min(2\ell,\lfloor nk_2\rfloor)-e$. The factor $q^e$ is canceled by the bound $q^{i-e}$ for $b$ at this $e$. Sum over $e$, $g\mid h$ and $P$ to obtain $e_2$.

\smallskip\noindent\emph{Bound 3 (uniformity in $a$ for fixed $d$).} Reverse the summation, fixing $P,d,a$. For $d=u_d^2d_{\rm sf}$, $\deg u_d=e$, the nonzero $Q_1$ is $u_dW(d_{\rm sf},a)$; the latter has degree at most $\lfloor nk_1\rfloor-e$. If this is $<2\ell$ the event is empty. Otherwise the uniform Wronskian estimate costs $q^{-2\ell}$, because $P\nmid d$. There are at most $q^{\deg h}$ choices of $b$ since it is fixed modulo $d/(d,a)$ and $i\le j$. Summing $d,a,P$ gives $O_{q,h}(q^{n+j-i-\ell})$.

\smallskip\noindent\emph{Bound 4 (semilinear count of $P,d$).} The event $Q_2=0$ costs $O_{q,h}((n+1)^2q^{n-\lfloor nk_2\rfloor})$. Indeed, write $b=u_b^2 b_{\rm sf}$ and apply Wronskian uniformity and the count of $d$ for fixed $b,c$ as above. Each nonzero $Q_1$ accounts for at most $n$ primes. For $Q_2\ne0$, put $V=Q_1/P^2$, $d_2=\deg Q_2$, $D_0=\lfloor(i+j+\deg h+1)/2\rfloor$. The constraint becomes
\[
 bVP^2+dQ_2=\sqrt{(bdh)'}.
\]
For fixed $b,V,Q_2$ let $A^2S$ be the monic associate of $Q_2/(Q_2,bV)$ with $S$ squarefree, and put $M=\deg(AS)$. The number of pairs $(P,d)$ is at most
\[
 q^{(\ell-M)_+}\,2^{\min(\ell,M)+(D_0-d_2)_+}.
\]
Indeed, absorb the leading coefficient into the quotient in division by $Q_2$. Write $P^2=T^{2\ell}+p(T^2)$ with $\deg p<\ell$. Division of $bVP^2$ by $Q_2$ expresses $d$ as its quotient plus a correction $w$ of degree $<(D_0-d_2)_+$, as the right side has degree $<D_0$. The displayed equation becomes an affine equation on $(p,w)$ whose linear part is the remainder of $bVp(T^2)$ plus $wQ_2$, and whose other part is inverse-Frobenius semilinear (take the square root of the derivative of $bh$ times the quotient plus correction). The kernel of the linear part requires $w=0$ and $Q_2\mid bVp(T^2)$. This says that the coefficientwise square root of $p$, as a polynomial in $T$, is a multiple of $AS$. The kernel therefore has dimension $(\ell-M)_+$. For a linear map of rank $r$ plus a Frobenius-semilinear map, each fibre has size at most $q^{\dim\ker}2^r$. To see this, restrict to cosets of a complement to the linear kernel. In the complement, a minimal linear dependence among binary-independent solutions of the homogeneous equation, normalized to have one coefficient equal to one, can be subtracted from its Frobenius transform after applying the linear map. Its injectivity forces all the coefficients to be Frobenius-fixed, a contradiction. Differences handle the affine case.

It remains to sum this fibre bound over $b,V,Q_2$. Factor $(Q_2,bV)=g_1g_2$ with $g_1\mid b,g_2\mid V$. For fixed degrees of $g_1,g_2,A,S$, the number of triples $(b,V,Q_2)$ is $O_q(q^{i+\lfloor nk_1\rfloor-2\ell+M})$, since the choices of $g_1,g_2$ cancel the counts lost in their multiples, and choosing $A,S$ costs $q^M$. The parity of $n-i+j$ fixes the monic leading term of $V$ or allows all coefficients below the top bound. For fixed $b,d,Q_1$, the odd coefficients of $u$ are fixed, hence at most $q^{\lceil m/2\rceil}$ pairs $a,c$ remain. Multiply the last two counts by the bound for $(P,d)$. The identity $i+\lfloor nk_1\rfloor+\lceil m/2\rceil=n+O(1)$ reduces the remaining factor to
\[
 q^{\max(M,\ell)-2\ell}\,2^{\min(\ell,M)+(D_0-d_2)_+}.
\]
Since $M\le d_2\le\lfloor nk_2\rfloor$, replacing $M,d_2$ by $\lfloor nk_2\rfloor$ increases this bound: any excess in the exponent of $2$ is at most the increase in the exponent of $q$, using $\min(t,\ell)+\max(t,\ell)=t+\ell$. Finally $(D_0-\lfloor nk_2\rfloor)_+\le(j-n/2)_++O_h(1)$. Summing the four degree indices costs $O((n+1)^4)$ and gives $e_4$.

\smallskip\noindent\emph{Bound 5 (Fourier completion of the condition on $b$).}
Here we count square divisors of $Q_1$ by completing the condition on
the degree of $b$. The Fourier sum is taken over a squarefree divisor
of $d$. This makes its poles simple after taking the trace, even though
the congruence to be counted has a square in its denominator.

Fix a prime $P$ of degree $\ell$ coprime to $hbd$, and restrict to
$0\ne Q_1$ divisible by $P^2$, with $\deg\operatorname{pow}(d)<R_d$.
Write
\[
 d=g^2 M,\qquad M=g_h d_0,\qquad g_h=(M,h),
 \qquad s_g=\deg g,\quad d'=\deg d_0 .
\]
Here $M$ is squarefree: take each prime exponent of $d$ modulo two
in $M$ and half the remaining exponent in $g$. Thus $2s_g<R_d$,
$g_h\mid h$, $(d_0,h)=1$, and $d'=j-2s_g-\deg g_h$.
Set $A=n-i$ and $K_W=\lfloor(A+\deg M)/2\rfloor$.
Let $D$ be an integer satisfying
\[
 1\le D,\qquad D+\lfloor R_d/2\rfloor+2\ell
 \le\lfloor(A+j)/2\rfloor,\qquad
 \max(i,D)+R_d+\deg h<j .
\]
In particular $i,D<d'$ and $D\le K_W-2\ell$.
Since $W(d,a)=gW(M,a)$ and $(P,g)=1$, write
$W(M,a)=P^2V$, $V=V_{\rm hi}+V_{\rm lo}$,
where $T^D\mid V_{\rm hi}$ and $\deg V_{\rm lo}<D$.
There are $q^{K_W-2\ell-D}$ possible high parts. In fact if $A+\deg M$
is odd, $(Ma)'$ is monic of degree $2K_W$ and $V$ is monic of
degree $K_W-2\ell$. In the even case $\deg V<K_W-2\ell$.

Squaring $W(M,a)$ and reducing modulo $d_0$ gives
$P^4V^2\equiv M'a$. The equation $ab+h=cd$ therefore gives
\[
 P^4 V^2 b\equiv hM'\pmod{d_0}.
\]
Since $M$ is squarefree, $hM'$ is a unit modulo $d_0$. Thus $(V,d_0)=1$.
For any such $V$, the possible $b$ must be the representative of
$hM'/(P^4V^2)$ modulo $d_0$ of degree less than $d'$. It must belong
to $T^i+F[T]_{<i}$, where $F[T]_{<i}$ denotes the polynomials of
degree less than $i$.

For fixed $V$, $M$ there are at most $q^{A-K_W}$ possibilities for $a$.
Indeed if $a_0$ is one solution then $(M(a-a_0))'=0$ and
$M(a-a_0)$ is a square. Since $M$ is squarefree we obtain
$a-a_0=M u^2$, with $2\deg u<A-\deg M$.
This gives $q^{\lceil(A-\deg M)/2\rceil}=q^{A-K_W}$.
The general fibre count used in the proof allows a further
$q^{\deg h}$ choices for $(b,c)$ at fixed $a,d$. For two solutions
their $b$'s differ by a multiple of $d/(a,d)$, and $(a,d)\mid h$,
so their monicity and $i\le j$ give the bound. The value of $c$ is
determined by $b$.

Write $\operatorname{res}_{d_0}$ for the top coefficient of a reduced
representative as in the upper range. The degree condition on $b$ is
detected by averaging the characters indexed by
$\deg r<d'-i$, with normalization $q^{-(d'-i)}$. The factor involving
$T^i$ has modulus one. The inner sum in absolute value is consequently
\[
 \left|\sum_{\substack{\deg V_{\rm lo}<D\\(V,d_0)=1}}
     \psi\left(\operatorname{res}_{d_0}
              \frac{rhM'}{P^4V^2}\right)\right| .
\]
For a root $\alpha$ of $d_0$, let
$c_\alpha^2=r(\alpha)h(\alpha)M'(\alpha)/(d_0'(\alpha)P(\alpha)^4)$.
Lagrange interpolation expresses the residue as the square of
$\sum_{\alpha}c_\alpha/V(\alpha)$. This sum belongs to $F$
by Frobenius invariance, so its square has the same absolute trace.
All $d'$ denominators still specify the domain of the character.
Exactly $d'-\deg(r,d_0)$ of these distinct evaluation points have
nonzero numerator, where $(r,d_0)$ denotes the monic gcd.
For $r\ne0$ and $\deg(r,d_0)<d'-D$ the geometric bound therefore
gives
\[
 (D+1)\,\mathcal E(\max(2,j/D))^D q^{(D+1)/2}.
\]
Indeed the dimension is $D$, the number of hyperplanes is
$d'\le j$, and these directions satisfy the activity requirement.

We count the exceptional characters together with their moduli. For
$r=0$ there are at most $q^{d'}$ possible $d_0$, each with inner sum
bounded by $q^D$. For $r\ne0$ and $t=\deg(r,d_0)\ge d'-D$, factor out
the monic gcd from both polynomials. There are at most
$q^t q^{d'-t} q^{d'-i-t}$ choices of the gcd, the remaining monic
factor of $d_0$, and the remaining factor of $r$. Here $t<d'-i$ since
$r\ne0$. Summing over $t$ gives at most $(d'+1)q^{d'-i+D}$ pairs,
again with inner sum at most $q^D$. All other pairs number at most
$q^{d'}q^{d'-i}$.

For clarity, the factor multiplying these three estimates at fixed
$P,s_g,g_h$ is at most
\[
 q^{\deg h}\,q^{s_g}\,q^{A-K_W}\,q^{K_W-2\ell-D}\,q^{-(d'-i)} .
\]
These are the multiplicities of $(b,c)$, $g$, $a$, and the high part
of $V$, followed by the Fourier normalization. After allowing $q^\ell$
choices for $P$ the three contributions, apart from the common
factor $q^{\deg h}$, are bounded by
\[
 \begin{split}
 &q^{n+s_g-\ell},\qquad
 (j+1)q^{n+D+s_g-i-\ell},\\
 &(D+1)\mathcal E(\max(2,j/D))^D
                 q^{n+j-i-\ell-D/2+1/2}.
 \end{split}
\]
The last inequality uses $d'+s_g\le j$. Summing over $s_g,g_h$
costs at most $(R_d+1)2^{\deg h}$. Taking $D=\lceil n\theta\rceil$
gives the three normalized terms in $e_5$, with an additive
$s_g/n\le R_d/(2n)$ in the first two and a rounding error $O(1/n)$.
In the range $\theta>.073$, $j/n\le.55$, the geometric saving rounds in
the favorable direction: $\max(2,j/D)\le\max(2,j/(n\theta))<8$ and
$\mathcal E(8)<2^6$, so $1/2-\log_q\mathcal E(\max(2,j/(n\theta)))>0$ for
$q\ge2^{19}$.

\smallskip\noindent\emph{Choosing a bound.}
We show that one exponent saves at least $.003$ before the rounding allowance. Throughout $x>.003$ and $m_0\ge.031$.
\begin{itemize}
\item If $v\ge .28$, use Bound 2 up to $x=.21$. Indeed $v-x\ge.07$ and $k_2-x\ge .225-.21$. For $x>.21$ use Bound 4, which gives $e_4\le\max(.36-.42,-.21)+(.36+.05)/19<-.003$.
\item Suppose $v<.28$. Up to $x=m_0/2-.003$, Bound 1 gives $e_1\le-.003$. Above this cutoff, Bound 3 applies whenever $x\ge v+.003$. These two choices exhaust the range if $v\le m_0/2-.006$.
\item For $v<.28$ and $x>m_0/2-.003$ still unaccounted for, use Bound 2 when $x\le v-.003$. Here $k_2>.36$ and $x<.28$. Only the strip $|x-v|<.003$ remains.
\end{itemize}

In the remaining strip we apply Bound 5. Since $v<.28$ and $x<v+.003$, we have $\theta>.493-1.5v>.073$. We also have $x>m_0/2-.003\ge.0125$, whence
\[
 j/n-\theta=2x-m_0/2+.001>x-.002>.0105,
 \qquad j/(n\theta)<.55/.073<8 .
\]
These margins allow the integer choice $D=\lceil n\theta\rceil$ in Bound 5. The $.001n$ subtracted in $n\theta$ absorbs $\lfloor R_d/2\rfloor$ and rounding, since $R_d/2\le n/16000+1$. The second degree condition follows from $j/n-\theta>.0105$ and $(j-i)/n=v>x-.003>.0095$, as $R_d+\deg h\le n/8000+O_h(1)$.

We have $\log_2\mathcal E(8)<6$ from $2\cdot8^8/7^7<64$. The cancellation in the last term of $e_5$ therefore exceeds $.073(1/2-6/19)>.013$ in units of $n$. Moreover $\theta-i/n-x=m_0/2+v-3x-.001<.005-x<-.0075$, since $x>m_0/2-.003\ge.0125$. The three terms of $e_5$ are at most $-.003$ before the square-factor and rounding allowances. These leave a saving of at least $.001n$ for all sufficiently large $n$. Each of the $O(n)$ large-prime degrees contributes at most $O_{q,h}((n+1)^4q^{(1-.001)n})$. Combining with the small-prime bounds proves even a saving of $n/10^6$ in the $Q_1$ exceptional count, since $T_0\ge.031n/2000$. The $b$ cutoff is the smallest of the remaining elementary cutoffs and saves $R_s/8+O(1)>n/20000000$ eventually. This proves the lemma.
\end{proof}

\subsection{Simultaneous fibres and the last numerical inequality}

We return to the correlation $R(i,j)$. Since $|\mu|\le1$, Lemma~\ref{lem:twin-measure} already gives an acceptable bound for the contribution of the exceptional quadruples. For the remaining ones we fix $b,d$ and the odd-coefficient polynomial $B$ of $u$, then sum over the even coefficients of $u$. The two fourth-power parameterizations must use the same cosets, since the original congruence links $a$ and $c$. We describe the common congruence modulus, count its free coefficients, and check the hypothesis on active poles.

Put $g_1=(a_0,d)$, $g_2=(c_0,b)$. Then $g_1g_2\mid h$ since $(b,d)=1$. If either has a repeated factor the entire sum vanishes. Otherwise take their constant M\"obius factors out and impose the coprimality of each with its respective quotient. We now have
\[
  a/g_1=A+d'u,\qquad c/g_2=C+b'u,\qquad
  b'(A+d'u)+d'(C+b'u)=h'=h/(g_1g_2),
\]
where $d'=d/g_1$, $b'=b/g_2$ and $(A,d')=(C,b')=1$.
Decompose $u=u_*+\Phi(w)$ as in Proposition~\ref{prop:four-fibre}, keeping fixed the polynomial $a_1$ of coefficients of $u$ in degrees $2\bmod4$. The lengths of $a_1,w$ are $J=\lfloor(m+1)/4\rfloor$, $D=\lceil m/4\rceil$. For either form $r+M\Phi(w)$ the polynomial $Q$ given by $Q(T^2)=(Mr)'$ is obtained from $W(M,r)$ by squaring every coefficient. Its factor degrees are those of the Wronskian. It is independent of $a_1$. Its degree is $\deg M+\deg B$ because in $(M(A+Mu_*))'=(MA)'+M^2 u_*'$ (and correspondingly for $C$), the latter term has degree $2\deg M+2\deg B$, strictly greater than the former. This follows from $\deg A<\deg d'$ for the first form. For the second use $c_0=(a_0b+h)/d$, giving $\deg c_0<\deg b$ or $\deg c_0\le\deg h<2\deg B$.

For each form take the factor $J_a$ or $J_c$ of the monic associate of $Q$ containing its full powerful part and those simple factors over repeated roots of $M$ (in the variable $T^2$). All other simple roots are good. Take $Q_0=J_aJ_c$. Freeze $w$ modulo $Q_0$ and, when $m$ is even, its top $e= m/2-\deg B$ coefficients. Set $e=0$ for odd $m$. The conclusion of Proposition~\ref{prop:twisted-fibre} applies on each nonvanishing coset for both forms. Here is the detail at infinity for even $m$. For $P=(r+M\Phi(w))M^3$, $P_1=P'=M^2Q(T^2)$ is fixed. In the notation of that proposition the term $T^3P_4/P$ has fixed residue. The remaining fraction has numerator of degree $\le3\deg P-3$ and denominator $PP_1^2$. The difference for two parameters with the top $e$ coefficients fixed has denominator of degree $2\deg P+2\deg P_1$ after cancellation and numerator of degree at most $3\deg P-3+4\deg M+4(D-e-1)$. Since $\deg P=m+4\deg M$ and $\deg P_1=4\deg M+2\deg B$, subtraction shows that this degree is at most the denominator degree minus two. Indeed $4(D-1)\le m-1$ and $e=m/2-\deg B$. Thus its residue is fixed. The finite-pole calculation uses only $(Mr)'=Q(T^2)\ne0$ and its factorization and applies in either parity.

Dividing the original forms by $g_1,g_2$ divides their Wronskians by these same factors. This cannot increase powerful degree. The simple factors at repeated roots of a multiplier have total degree at most the powerful degree of that multiplier. Lemma~\ref{lem:twin-measure} therefore gives
\[
 \deg Q_0+e < m/2000+4m/40000=.0024(m/4).
\]
The free dimension $D'=D-\deg Q_0-e$ exceeds $.9976(m/4)\ge .0077314 n$. We may use the slightly smaller bound $.0077313 n$. An entire coset is zero if a frozen repeated root fails the required coprimality. All other frozen denominators and phases are constant. The coprimality conditions involving $g_1,g_2$ add at most $\deg g_1+\deg g_2$ zero-residue hyperplanes. The number $K$ of hyperplanes, counted even before combining identical ones, is bounded by
\[
  \deg d'+\deg b'+2\deg B+\deg g_1+\deg g_2\le n+\deg h .
\]
In particular $K/D'\le129.4$ eventually for fixed $h$. The pole data descend because their defining evaluations, unique square roots, and changes of variable commute with the $q$th power map.

\smallskip\noindent\emph{Counting active poles.} Consider the good roots $\beta$ for the first form for which $Q_0(\beta)h'(\sqrt\beta)\ne0$. There are at least
\[
 \deg d'+\deg B-\deg J_a-\deg J_c-\deg h
 \ \ge\ D'-1+J-\deg h .
\]
The first inequality counts good roots and then excludes the zeros of $J_c$ and $h'$. The second uses $D+J\le\lfloor m/2\rfloor+1$ and the definition of $e$. A pole at such a root cannot have the same shift as a pole of the other M\"obius phase, because equality of shifts at $t=\sqrt\beta$ gives $(A+d'u_*)(t)b'(t)=(C+b'u_*)(t)d'(t)$, which forces $h'(t)=0$. Coincident hyperplanes from $g_1,g_2$ carry zero residue. The numerator of the first phase vanishes exactly if $W_2(r,M)=Mr_2+M_2r$ vanishes at $t$. Increasing $a_1$ from zero to its assigned value adds $M^2 a_1(T^4)$ to $W_2$. Since $M(t)\ne0$, inactivity prescribes just one value of $a_1(\beta^2)$.

Write $d_h=\deg h$ and set $J_0=J-d_h$. For large $n$ one has $J_0>0$. Failure to obtain $D'-1$ active points thus prescribes $J_0$ evaluations, and occurs for at most $q^{d_h}\binom{n}{J_0}$ choices of $a_1$, by polynomial interpolation. The set of candidate roots has size at most $n$ by its degree bound. Since $J_0=m/4+O_h(1)$ and $m\ge.031n$, $n/J_0\le135$ eventually. The binomial bound at $\rho=135$, with $\mathcal E(135)<270\exp(1)<2^{10}$, gives at most $(n+1)q^{d_h+10J/19}$ bad choices. The full $w$ sum can be bounded trivially on this set.

\smallskip\noindent\emph{Summing the fibres.} On every good coset the geometric estimate costs at most $(D'+1)\mathcal E(129.4)^{D'}q^{(D'+1)/2}$. Dividing by $q^{D'}$ gives an exponential saving. In fact $\mathcal E(\rho)=2\rho(1+1/(\rho-1))^{\rho-1}<2\rho\exp(1)$, so $\mathcal E(129.4)<704$. As $11^{21}<2^{73}$, one has $704<2^{199/21}$ and $\mathcal E(129.4)q^{-1/2}\le q^{-1/1000}$ at $q\ge2^{19}$. The factor $q^{1/2}(D'+1)$ occurs just once, after summing over the $q^{D-D'}$ cosets. The inactive and exceptional sums above therefore give
\[
 |R(i,j)|\ll_{q,h}(n+1)^5 q^{(1-1/20000000)n}.
\]
Indeed the good $a_1$'s save $D'/1000$ in the exponent, and the bad ones save $9J/19$ up to a constant depending on $h$. The parametrization has at most $q^n$ quadruples, and the exceptional count already has the asserted bound. The finitely many $g\mid h$ removed before the parametrization affect only the constant.

In this argument the constraints on the exponential growth of Betti numbers nearly meet the available square-root saving. At the upper-range corner $i/n=j/n=s/2$ the value $535/2062$ is attained, and the pole ratio in that computation reaches six. The lower-range comparison pits the cost of about $129$ poles per free coefficient against $q^{1/2}$. Both inequalities have slack at $2^{19}$, while the upper-range comparison at its limiting corner already fails for $2^{18}$: $\mathcal E(6)>29$ whereas $(2^{18})^{535/2062}<27$. The constants for the exceptional sets and the final power saving are weakened several times.

There are at most $(n+1)^2$ pairs of complementary degrees and $ij\le n^2$. Both ranges together give $|T_{>}|\ll_{q,h}(n+1)^9 q^{(1-1/20000000)n}$. Absorb the polynomial factor by halving that saving. Increasing the constant to cover the finitely many smaller degrees with $\deg h<n$ proves Theorem~\ref{thm:weighted} by Proposition~\ref{prop:twin-vaughan}. The exponent $1/40000000$ here was chosen before the shift.

\section{Prime counts and the limits of the method}\label{sec:scope}
We remove the prime powers in Theorem~\ref{thm:weighted} and explain how a power saving gives prime pairs in every large degree. We then record which features of the argument depend on keeping the shifts fixed.

\begin{proof}[Proof of Theorems~\ref{thm:count} and \ref{thm:infinite}]
A prime pair contributes exactly $n^2$ to the weighted correlation. If a proper prime power occurs on one side, its prime base has degree at most half the degree, which gives a saving without any cancellation.

Write $\pi_n$ for the number in Theorem~\ref{thm:count} at $X=q^n$, and take $n>\deg h$ with $n\ge1$. On $\mathcal M_n$ each von Mangoldt weight is at most $n$. The number of proper prime powers in $\mathcal M_n$ is at most $\sum_{1\le d\le n/2}q^d\le 2q^{\lfloor n/2\rfloor}$, since the degree $d$ determines the exponent once the prime base is chosen. Translation by $h$ permutes $\mathcal M_n$. Consequently
\[
 0\le\sum_{f\in\mathcal M_n}\Lambda(f)\Lambda(f+h)-n^2\pi_n
 \le 4n^2 q^{\lfloor n/2\rfloor}.
\]
Divide by $n^2$ and take $\varepsilon=\min(\delta,1/2)>0$ with $\delta$ from Theorem~\ref{thm:weighted}. Since $n=\log_q X$, this gives the claimed count and the order of its quantifiers. For fixed nonzero $h$ the ratio of the absolute error bound to the main term tends to zero because $n^2q^{-\varepsilon n}\to0$ and $\mathfrak S_q(h)>0$. Thus $\pi_n>0$ eventually. Choosing one such prime from each of those degrees gives infinitely many distinct primes.
\end{proof}

\subsection*{Scope}
The Euler factors already show a genuine local obstruction at $q=2$. A linear prime $P$ not dividing $h$ has two residue classes, both forbidden, so its factor is zero. In larger fields local positivity alone gives no control on the correlation error. The exponential cost of the arrangements and the density of exceptional strata constrain this proof. At $k=1$ the exact calculation in Remark~\ref{rem:one-shift} shows how far a single correlation may lie below the uniform estimate.

For general shifts, the cost of coincidences of poles involves the degrees of the differences of the shifts. The argument absorbs this fixed cost as the degree grows. The asserted power saving is uniform in its exponent, with a shift-dependent constant. The results concern the ring of polynomials in one variable and the fixed-field limit. Other forms of averaging over this ring give different statements. For example logarithmic two-point cancellation is known for every fixed field \cite{KlurmanEtAl}, and certain monomial prime gaps are known to occur under degree and field-size hypotheses \cite{CastilloEtAl}.

\subsection*{Notation index}
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Symbol & Meaning\\
\midrule
$F=\mathbb F_q$, $\bar F$, $\Omega$ & The fixed finite field, its algebraic closure, and the algebraically closed field over which we study hyperplanes in Section~\ref{sec:geometry}. In Theorem~\ref{thm:geo-sum}, $\Omega=\bar F$.\\
$\mathcal M_n$, $|f|$ & Monic polynomials of degree $n$, and the norm $q^{\deg f}$ for $f\ne0$.\\
$k$ & Number of shifts in the M\"obius correlation.\\
$\mu$, $\Lambda$ & Polynomial M\"obius and von Mangoldt functions.\\
$\mathfrak S_q(h)$, $\nu_h(P)$ & Singular series and the number of excluded classes at $P$.\\
$\psi(x)$, $\wp(x)$ & $(-1)^{\operatorname{Tr}_{F/\mathbb F_2}x}$ and $x^2+x$.\\
$\delta(f)$, $f_j=f^{[j]}$ & Berlekamp's root invariant and the $j$th Hasse derivative.\\
$\Phi(w)$ & $w(T^2)^2$, the fourth-power fibre parameter.\\
$D$, $K$, $B(D,K)$ & Number of free coefficients, number of denominators, and total Betti-number majorant.\\
$\mathcal L_R(g)$, $H_c^i$ & Sign sheaf of $z^2-z=g$ with coefficients $R$, and compactly supported cohomology.\\
$\operatorname{Sw}$, $\mathcal E(y)$ & Swan conductor and the exponential rate $2y^y/(y-1)^{y-1}$.\\
$L$, $i,j$ & Divisor degree cutoff, then the degrees of the complementary factors $b,d$.\\
\bottomrule
\end{tabularx}
\end{center}

\subsection*{Provenance}
Neon wrote the Lean proof. The investigator used several commercially available models during the investigation. The exposition was generated with GPT-6.2 Astra in OpenAI Codex. The investigator has checked and understood some parts of the argument.

\appendix
\section{The Lean certificate}\label{sec:certificate}

The certificate identifies six propositions about finite fields, polynomials and real numbers. We describe which propositions the kernel checked, how they were compared with their specifications, and what evidence survives for the checking runs.

\subsection{The development}
The formal proof \cite{Certificate} is available at
\href{https://github.com/zpconn/char2-chowla-twin-primes/tree/v1.0.0}{\texttt{zpconn/char2-\allowbreak chowla-\allowbreak twin-\allowbreak primes}, release \texttt{v1.0.0}}.
The release points to commit \texttt{46246a9}. Its manifest pins Mathlib at
\texttt{56a0058} (tag \texttt{v4.35.0}) and AxiomMath/Stacks at \texttt{c496df0}.
The compiler is Lean~4.35.0. The project's 36 production modules total
97,751 lines including comments and blank lines. The file \texttt{external.lean}
contains an empty namespace. The cohomological results enter through proofs
in the imported libraries. The Stacks project distinguishes a human-reviewed
tier from \texttt{StacksFrontier}, whose proofs were written by AI agents,
checked by the kernel and identified by the maintainers as needing human
review. The project adapts characteristic-independent tools in
\texttt{lean/Lib/Etale} from Axiom Math's formalization of the
odd-characteristic argument in \texttt{LeanEval-solutions}. The
characteristic-two development is under \texttt{lean/New}.

\subsection{Reading the six propositions}
The definitions of norm, primes, indicator and singular series in
\texttt{lean/Statements.lean}, \S0, come from Thomas Browning's LeanEval
statement (\href{https://github.com/leanprover/lean-eval/blob/063acb7/LeanEval/NumberTheory/ChowlaAndTwinPrimeOverFqT.lean}{commit \texttt{063acb7}}).
The terms agree. One documentation string, attached to
\texttt{norm\_eq\_cardQuot}, has the additional words \emph{defined to be}.
There are five direct Mathlib imports in the statement file.
The proof imports in \texttt{main.lean} enlarge the collection of structures
which Lean can infer automatically. Line 30 disables
\texttt{IsDomain.of\_isSimpleRing} and
\texttt{IsPrincipalIdealRing.of\_isSimpleRing} within the statement section.
This makes the implicit structure arguments in the public declarations
identical to those selected in the environment of the five imports.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Declaration in \texttt{main.lean} & Statement in the text\\
\midrule
\texttt{chowla\_char\_two} & \ref{thm:chowla} (Möbius correlation)\\
\texttt{singularSeries\_pos\_char\_two} & \ref{thm:positive} (positivity)\\
\texttt{twin\_primes\_char\_two} & \ref{thm:weighted} (weighted prime pairs)\\
\texttt{twin\_primes\_count\_char\_two} & \ref{thm:count} (prime-pair count)\\
\texttt{twin\_primes\_infinite\_char\_two} & \ref{thm:infinite} (existence by degree)\\
\texttt{𝔖\_q\_multipliable} & \ref{thm:product} (product convergence)\\
\bottomrule
\end{tabular}
\end{center}

The following excerpts reproduce the definitions from \texttt{lean/Statements.lean}
and the six theorem signatures from \texttt{main.lean}.

All six belong to the namespace
\texttt{ChowlaAndTwinPrimeOverFqT}. The first five use an implicit
natural number \(a\), the natural number \(q=2^a\), and the field
\texttt{GaloisField 2 a}. The symbol \(\Lambda\) denotes \texttt{vonMangoldt}.
The last uses a field \(F\) with a finite underlying type. In a sum
indexed by the subtype of monic polynomials of degree \(n\), the apparent
infinite-sum notation is a finite sum because this subtype is finite.
In the counting theorem the argument \(X\) belongs to the ordered
submonoid of powers of \(q\). The comparison holds as \(X\) tends to
infinity along that submonoid. In the final theorem, convergence
means that finite partial products tend to a real limit along inclusion
of finite sets of primes. This formulation permits a zero limit.

\begingroup
\LeanListingQuotes
\noindent\emph{Definitions from the statement file.}
\begin{Verbatim}[fontsize=\scriptsize]
def primes : Set F[X] :=
  {P : F[X] | P.Monic ∧ Irreducible P}
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
noncomputable def indicator (pred : Prop) : ℝ := if pred then 1 else 0
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
noncomputable def 𝔖_q (h : F[X]) : ℝ :=
  ∏' P : primes F, (1 - ‖P‖⁻¹ - ‖P‖⁻¹ * indicator (¬ (P : F[X]) ∣ h)) / (1 - ‖P‖⁻¹) ^ 2
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
def monicOfDegree (n : ℕ) : Set F[X] :=
  {f : F[X] | f.Monic ∧ f.natDegree = n}
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
noncomputable def vonMangoldt (f : F[X]) : ℕ :=
  if hf : ∃ P ∈ primes F, ∃ m : ℕ, 1 ≤ m ∧ f = P ^ m then hf.choose.natDegree else 0
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
noncomputable def chowlaThreshold (k : ℕ) : ℝ :=
  4 * (2 * (k : ℝ)) ^ (4 * k) / (2 * (k : ℝ) - 1) ^ (4 * k - 2)
\end{Verbatim}
\noindent\emph{Public theorem signatures from the main file.}
\begin{Verbatim}[fontsize=\scriptsize]
theorem chowla_char_two (k : ℕ) (hk : k ≥ 1) (hq : (q : ℝ) > chowlaThreshold k) :
    ∃ δ > (0 : ℝ), -- `δ = δ(k, q)`: chosen before the shifts
      ∀ h : Fin k → 𝔽_q[X], Function.Injective h →
        ∃ C > (0 : ℝ), -- `C = C(q, h₁, ..., hₖ)`
          ∀ n : ℕ, (∀ i, (h i).degree < n) →
            |((∑' f : monicOfDegree 𝔽_q n, ∏ i, moebius (f + h i) : ℤ) : ℝ)| ≤
              C * (q : ℝ) ^ ((1 - δ) * n)
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem singularSeries_pos_char_two (hq : q ≥ 2 ^ 19) (h : 𝔽_q[X]) (hh : h ≠ 0) : 𝔖_q h > 0
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem twin_primes_char_two (hq : q ≥ 2 ^ 19) :
    ∃ δ > (0 : ℝ), -- `δ = δ(q)`: chosen before the shift
      ∀ h : 𝔽_q[X], h ≠ 0 →
        ∃ C > (0 : ℝ), -- `C = C(q, h)`
          ∀ n : ℕ, h.degree < n →
            |(∑' f : monicOfDegree 𝔽_q n, (Λ (f : 𝔽_q[X]) : ℝ) * (Λ (f + h : 𝔽_q[X]) : ℝ)) -
                𝔖_q h * (q : ℝ) ^ n| ≤
              C * (q : ℝ) ^ ((1 - δ) * n)
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem twin_primes_count_char_two (hq : q ≥ 2 ^ 19) :
    ∃ ε > (0 : ℝ), -- there exists a power saving such that ...
      ∀ h ≠ 0, (fun X : powers q ↦ Set.ncard {f | ‖f‖ = X ∧ f ∈ primes 𝔽_q ∧ f + h ∈ primes 𝔽_q} -
        𝔖_q h * X / (Real.logb q X) ^ 2) =O[Filter.atTop] (fun X : powers q ↦ (X : ℝ) ^ (1 - ε))
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem twin_primes_infinite_char_two (hq : q ≥ 2 ^ 19) (h : 𝔽_q[X]) (hh : h ≠ 0) :
    {P : 𝔽_q[X] | P ∈ primes 𝔽_q ∧ P + h ∈ primes 𝔽_q}.Infinite ∧
      ∃ N : ℕ, ∀ n ≥ N, ∃ P : 𝔽_q[X], P.natDegree = n ∧ P ∈ primes 𝔽_q ∧ P + h ∈ primes 𝔽_q
\end{Verbatim}
\begin{Verbatim}[fontsize=\scriptsize]
theorem 𝔖_q_multipliable {h : F[X]} (hh : h ≠ 0) :
    Multipliable fun P : primes F ↦
      (1 - ‖P‖⁻¹ - ‖P‖⁻¹ * indicator (¬ (P : F[X]) ∣ h)) / (1 - ‖P‖⁻¹) ^ 2
\end{Verbatim}

\endgroup

\subsection{Verification record}
The job logs for
\href{https://github.com/zpconn/char2-chowla-twin-primes/actions/runs/47886490534}{GitHub Actions run 47886490534}
identify the tested commit as \texttt{46246a9} and the compiler as
\texttt{4.35.0}, commit \texttt{eb6cafb}. The runner restored compiled
Mathlib and Stacks dependencies and built the project in stages with
\texttt{lake build}, ending with \texttt{lake build Control}.
The three invocations below all exited with status~0.

\begin{Verbatim}[fontsize=\small]
python3 scripts/verify_proof.py --static
python3 scripts/verify_proof.py --statement-check
python3 scripts/verify_proof.py --leanchecker --workers 1
\end{Verbatim}

The static check compares the manifest revisions and imports and scans the
production files for forbidden tokens after stripping comments. It found
no \texttt{sorry}, \texttt{admit} or custom axiom.
The statement check loads the specification and the production declarations
in separate kernel environments. The specification imports only
\texttt{Statements}. All six theorem types and their lists of universe
parameters matched exactly. Thomas Browning wrote the Lean statement \cite{Browning} of
Sawin and Shusterman's odd-characteristic prime-pair theorem
\cite[Theorem~1.1]{SawinShusterman}. A separate check specialized its
conclusion to \(p=2\) and compared it with the conclusion of
Theorem~\ref{thm:count}. These expressions agree. Sawin and Shusterman's
theorem assumes \(p\) is odd. The isolated specification and the separate comparison
file \texttt{lean/Control.lean} contain deliberate placeholders for proofs
of the reference statements. The production theorems do not import
these placeholders.

For each of the six theorems and eight auxiliary results the dependency
audit returned \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. These are propositional extensionality, classical
choice and the identification of related elements in a quotient.
A second traversal through kernel declaration types and bodies visited
347,624 constants in their combined dependency graph and returned the
same list. The final job invoked \texttt{leanchecker -v} on each
production module. All 36 processes returned status~0.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}